\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tikz}
\usepackage[unicode,hidelinks]{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
\fi
\hypersetup{pdftitle={The exact complexity of stabilizing continuous-time linear systems by open-loop switching},pdfauthor={Haibo Lu}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{construction}[thm]{Construction}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ce}{\Sigma^0_1}
\newcommand{\er}{\exists\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\co}{conv}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\trace}{tr}
\DeclareMathOperator{\im}{im}
\title{The exact complexity of stabilizing continuous-time linear systems by open-loop switching}
\author{Haibo Lu\\\normalsize Shanghai Institute of Technology}
\date{2026-12-24}
\begin{document}
\maketitle

\begin{abstract}
Given a finite list of rational matrices, can one time-dependent convex
combination drive every solution of the resulting linear differential
equation exponentially to zero? We settle the NP-hardness conjecture of
Vlassis and Jungers. For their graph matrices, we prove NP-completeness and
determine the optimal growth exponent. A pointwise comparison shows that a
constant mixture attains it. In general, deciding whether a stabilizing
constant mixture exists is complete for the existential theory of the reals.
With at most two constant pieces per period, each using its own mixture, the
problem is undecidable and complete for the computably enumerable sets. This
holds even when the dimension and list length are fixed and all off-diagonal
entries are positive. For unrestricted switching, we give a polynomial-time
test in the plane and prove completeness for the computably enumerable sets
in dimension five, with a fixed list length and only one matrix varying.
\end{abstract}

\section{Introduction}

Vlassis and Jungers \cite[Problem~1]{VJ} ask whether a single
switching signal can stabilize a continuous-time linear system for
all initial states. Given rational matrices $A_1,\ldots,A_m$ of
order $d$, can we choose a Lebesgue measurable coefficient function in
\begin{equation}\label{eq:system}
   \dot x(t)=A(t)x(t),\qquad
   A(t)\in\co\{A_1,\ldots,A_m\},
\end{equation}
so that $x(t)\to0$ for every $x(0)\in\R^d$? For this existence
question we can equivalently require
$\norm{x(t)}\le C e^{-\gamma t}\norm{x(0)}$ with $C,\gamma>0$.
By Proposition~\ref{prop:period} we can even require a periodic,
piecewise constant signal taking values among the listed matrices.

We must choose the signal independently of the initial state.
Allowing the signal to depend on that state leads to the problems
studied by Jungers and Mason \cite[Definition~1]{JM} and Lu and
Zhang \cite[Definition~1]{LZ}. Stability under every signal is a
stronger requirement.

A constant signal suffices precisely when the polytope contains a
Hurwitz matrix, one whose eigenvalues all have strictly negative real
parts. Vlassis and Jungers \cite[Corollary~1]{VJ} proved that deciding
whether such a matrix exists is NP-hard. In their reduction from
Independent Set, a Hurwitz matrix exists exactly when the graph
has an independent set of the required size. They conjectured that
the same reduction proves NP-hardness for switching in \eqref{eq:system}
\cite[Conjecture~1]{VJ}. The missing implication is that if the graph
has no such set, even a time-dependent choice must fail.

\subsection{The graph problem}

Let $G$ be a simple undirected graph on $n$ vertices with adjacency
matrix $C_G$ and independence number $\alpha(G)$. Write
$\Delta_n=\{p\in\R^n:p\ge0,\ \one\tr p=1\}$. For an integer
$j\in\{2,\ldots,n\}$ put $b=1/(j-1)$. The matrices in
\cite[eq.~(13)]{VJ} and their mixtures are
\begin{equation}\label{eq:graph}
    B(e_i),\quad 1\le i\le n,\qquad
    B(p)=
    \begin{pmatrix}-I_n&(I_n+C_G)p\\ p\tr&-b\end{pmatrix},
    \quad p\in\Delta_n .
\end{equation}
Let $\Phi_A(t)$ be the fundamental matrix with initial value $I$.
We write $\lambda$ for the infimum of
$\limsup_{t\to\infty}t^{-1}\log\norm{\Phi_A(t)}$ over all admissible
signals. With free holding times the following result applies both
to the listed matrices and to their convex hull.

\begin{mainthm}\label{th:A}
For \eqref{eq:graph} the optimal exponent is
\[
   \lambda=\frac{-1-b+\sqrt{(1-b)^2+4/\alpha(G)}}2 .
\]
The constant distribution uniform on a maximum independent set attains
this value in the hull. A stabilizing signal exists exactly when
$\alpha(G)\ge j$. The decision problem on this family is NP-complete.
\end{mainthm}

Thus switching succeeds on these instances exactly when a constant
choice does. This proves the conjecture of Vlassis and Jungers
\cite[Conjecture~1]{VJ}. For the initial state $(0,1)\in\R^n\times\R$,
the last coordinate under any signal is bounded below at every time
by that for the optimal constant choice, even when $\lambda=0$.
We can replace $I_n+C_G$ by a symmetric matrix $M$ in this comparison.
The entries of $M$ may be negative provided
$\min_{p\in\Delta_n}p\tr Mp\ge0$.

\subsection{How much time dependence is needed?}

For general matrices, how does the decision problem change if we
allow the signal to switch during a period? We count the constant
intervals, or \emph{pieces}, in a period. Each has a freely chosen
positive duration. In a \emph{convexified} period we may choose a
different point of the convex hull for each piece. The bound $k$ on
the number of pieces is independent of the number of input matrices.
A matrix is \emph{Metzler} if its off-diagonal entries are nonnegative
and \emph{strictly Metzler} if they are positive.

We write $\er$ for the class of problems polynomial-time many-one
reducible to the existential theory of the reals. A problem is
$\ce$-complete if it is computably enumerable and every computably
enumerable set reduces to it by a computable many-one map. Such a
problem is undecidable, although there is a procedure that halts
on precisely the positive inputs.

\begin{mainthm}\label{th:B}
For rational input the existence of a stabilizing period of one
convexified piece is $\er$-complete. This one-piece problem is decidable in
polynomial time if either $m$ or $d$ is fixed. For every fixed $k\ge2$ the
problem with at most $k$ convexified pieces is $\ce$-complete, even
with both $d$ and $m$ fixed. In the latter reduction all generators
are strictly Metzler with spectral abscissa zero. All but one are
fixed and commute with one another. On these inputs the answer agrees
with unrestricted free switching.
\end{mainthm}

In the reduction we use the second piece to test the effect of the
first. A long hold of one generator, the \emph{return}, approximates a rank-one
projection $uf$, where $f$ is a row and $fu=1$. For a product $X$
of the other flows, the only possible nonzero eigenvalue of $ufX$
is $fXu$. Each finite return is a convex combination of $I$ and
$uf$. We show that if $fXu\ge1$ for every such $X$, then $fWu\ge1$
for every product $W$, however often the return occurs. When the
other generators commute, we can realize their product in a single
convexified hold. We encode integers in its duration and weights using
the Diophantine representation theorem \cite[Theorem~8.3]{DPRM}
and a quantitative rounding argument.

\subsection{Fixed dimensions and arbitrary holding times}

The dimension in the two-piece reduction depends on a universal
polynomial. If we allow arbitrarily many pieces per period, five
dimensions suffice for undecidability. A \emph{proper cone} is a
closed, convex, pointed cone with nonempty interior. Invariance
means invariance under all positive-time flows of the listed generators.

\begin{mainthm}\label{th:C}
For a fixed finite number of rational generators, stabilization by
a single signal is $\ce$-complete in dimension five. The generators
can be taken to be $P-I$ with $P$ a projection of rank three or one.
Only one rank-one projection varies, with fixed image and entries
quadratic in a bounded rational parameter. All flows preserve an explicit
proper cone. In dimension six the problem is $\ce$-complete for a
fixed finite number of strictly Metzler generators.

In both reductions the traceless parts generate the full Lie algebra
of traceless matrices. No constant mixture is Hurwitz, and
$\lambda=0$ on negative instances. Each reduction works unchanged
for listed and convexified controls, with free time, any fixed positive
minimum dwell time, or any fixed sampling period with a fixed positive
minimum number of samples per hold. Timing parameters are computable
for the complexity statements.
\end{mainthm}

In free time, even the promise $\lambda\le-1$ or $\lambda=1$
leaves an undecidable problem on a separate family of order five
(Theorem~\ref{th:gap}). In the plane we give a polynomial-time
test for free switching. Thus the least dimension in which free
switching is undecidable for general rational lists lies between
three and five. The reduction fixes the list length but does not
determine this dimension for two modes.

How can a continuous flow simulate a discrete computation when
every step can be interrupted and every finite transition of
\eqref{eq:system} is invertible? We first encode the computation
by invertible planar matrices acting on lines. Quartz, Shevchenko,
De Sterck and Liu \cite[Section~5.1]{Q} use periodic digits and a
divisibility test in their work on planar matrix mortality. We adapt
their representation and the arithmetic of \cite{Four} to matrices
with positive determinant and prescribed eigenvalues. To control
a quadratic form near a given line, we need estimates in the usual
real metric even for incomplete operations.

We use three coordinates for a symmetric $2\times2$ matrix $X$ and
two for a vertex of a polygon. Along the edges we implement the
planar operations on a column $\zeta$ by storing $X=\zeta\zeta\tr$. For a
row $h$ the linear functional $X\mapsto hXh\tr$ then gives
$(h\zeta)^2$. After a jump to an unintended vertex, the least eigenvalue
of $X$ at the final readout has a positive lower bound uniform over
all continuations. We use $hXh\tr\ge\lambda_{\min}(X)\norm h^2$
to bound the readout. For an indefinite quadratic form we also control the mixed
entry relative to a diagonal entry through every circuit after the
last jump. These estimates cover all subwords arising
from finite holds. By pairing each word with its reversal we rule
out stabilization by any constant mixture in Theorem~\ref{th:C},
even on positive instances.

\paragraph{Organization.}
Section~\ref{sec:finite} reduces stabilization to a test on finite
products. Section~\ref{sec:graph} proves Theorem~\ref{th:A} by
comparing trajectories. Sections~\ref{sec:constant} and \ref{sec:two}
prove Theorem~\ref{th:B} and introduce the scalar test for a return.
Section~\ref{sec:plane} gives the planar algorithm. We encode
computations by planar products in Section~\ref{sec:digits} and
realize these products by projections in Section~\ref{sec:polygon}.
Section~\ref{sec:five} combines the projections with the scalar test
to prove Theorem~\ref{th:C} and the exponent gap.
Appendix~\ref{sec:program} gives the integer simulation used in
Section~\ref{sec:digits}. Appendix~\ref{sec:example} illustrates the
projection inequalities on a rational polygon.

\paragraph{Conventions and notation.}
We use real column vectors, Euclidean norms and the induced operator
norms. The transition from $s$ to $t$ is $\Phi_A(t,s)$, with
$\Phi_A(t)=\Phi_A(t,0)$. We denote the standard basis vectors by
$e_i$, the all-ones column by $\one$, the spectral abscissa by
$s(A)$ and the spectral radius by $\rho(X)$. Products act from
right to left. We list instructions in chronological order. The
empty product is $I$. We encode rational data in binary. Finite
lists are nonempty and may contain repetitions.

\section{Finite products and strict stabilization}\label{sec:finite}

A strict contraction at the end of an admissible finite word
suffices for stabilization. Since strict contraction persists
under approximation, we can use real durations in proofs and a
countable search for positive instances. Finite products also
determine the optimal exponent, even when it is zero as in some
graph instances and in the reductions.

\begin{defn}\label{def:holds}
For a list $\A=(A_1,\ldots,A_m)$, a \emph{hold} is the transition
$e^{tB}$ over a constant interval of duration $t>0$.
Listed holds use $B\in\A$, and convexified holds use $B\in\co\A$.
A word $W=e^{t_rB_r}\cdots e^{t_1B_1}$ has duration $T(W)=\sum_i t_i$.
In free time we allow all measurable signals with values in the
indicated set. With minimum dwell $\tau>0$ we concatenate holds of
length at least $\tau$, allowing a final infinite hold. On a grid of
step $\gamma>0$ durations are integer multiples of $\gamma$ of at
least $h$ steps, where $h\ge1$ is fixed. We use $\lambda$ as in the
introduction for each specified control and timing class.
\end{defn}

Listed and convexified controls have the same optimal exponent in
free time. We make no such identification on a grid or under a
minimum dwell constraint.

\begin{prop}\label{prop:period}
In each class of Definition~\ref{def:holds},
\begin{equation}\label{eq:rate}
 \lambda=\inf_{T(W)>0}\frac{\log\norm W}{T(W)}
         =\inf_{T(W)>0}\frac{\log\rho(W)}{T(W)}
\end{equation}
over the corresponding finite words. In free time both control sets
give the same value. A single signal driving every state to zero
exists if and only if $\lambda<0$, equivalently if some allowed word
has spectral radius less than one.
\end{prop}

\begin{proof}
Let $L=\max_i\norm{A_i}$. On an interval of length $\delta$ the
transition differs from $I+\int A$ by at most
$L^2\delta^2 e^{L\delta}/2$, by the iterated integral series. The
average of $A$ belongs to the hull. Holding the listed matrices for
the proportions of this average gives the same first two terms.
On $N$ equal intervals covering $[0,T]$, telescoping the products
and using $\norm{\Phi_A(t,s)}\le e^{L(t-s)}$ bounds the total error by
\begin{equation}\label{eq:error}
                        L^2 T^2 e^{LT}/N .
\end{equation}
In particular each free endpoint belongs to the closure of the listed
endpoints at the same time.

Let $\mu$ and $\nu$ be the two infima in \eqref{eq:rate}, in that
order. We have $\nu\le\mu$. Repeating $W$ gives exponent
$\log\rho(W)/T(W)$ by the spectral radius formula and the bounded
transitions within a period. Thus $\lambda\le\nu$.
Every free endpoint has norm at least $e^{\mu T}$ by \eqref{eq:error},
using even the listed infimum. With time constraints the same bound
holds at the ends of completed holds, an unbounded sequence of times.
A final infinite hold can be subdivided at admissible lengths. Hence
$\lambda\ge\mu$ in each case, with the asserted equality between the
two free infima.

If all states tend to zero under one signal, the images of a basis
tend to zero together. All sufficiently late endpoints have norm less than one, including
endpoints at completed holds. By \eqref{eq:error}
or directly, a finite word has this property. Conversely, repetition
of a word of spectral radius less than one gives an exponential bound
for every state.
\end{proof}

When the number of pieces is bounded, we test the spectral radius
of the period itself. Taking a power to obtain a contraction in norm
may exceed the bound on the number of pieces.

\begin{cor}\label{cor:search}
For computable timing parameters, strict stabilization in each class
of Definition~\ref{def:holds} is computably enumerable. The same holds
if we prescribe an upper bound on the number of pieces per period.
In free time $\lambda<c$ for
rational $c$ reduces to stabilization by replacing every $A_i$ by
$A_i-cI$.
\end{cor}

\begin{proof}
Enumerate words with positive rational durations in free time, rational
durations certified strictly above the computable minimum for dwell, or allowed integer
lengths on a grid. Rational weights are dense in the simplex.
A strict success persists under these approximations, including a
small increase of a hold at the minimum. For each enumerated $W$,
test in parallel $\norm{W^q}<1$ for positive integers $q$. Matrix
exponentials admit certified rational approximations by their series.
One may test the Frobenius norm instead, since $W^q\to0$ exactly when
$\rho(W)<1$. Interleaving the searches proves the assertion without
requiring a decision at equality. The scalar shift multiplies every
endpoint by $e^{-cT}$.
\end{proof}

\section{A comparison for the graph matrices}\label{sec:graph}

For the graph matrices \eqref{eq:graph}, write the state as
$(x,y)\in\R^n\times\R$. The last equation,
$\dot y=p(t)\tr x-by$, suggests comparing the last coordinates
for different signals. We eliminate $p(t)\tr x$ by differentiating
a quadratic expression. In the resulting equation for $y(t)^2$,
the term $e^{-2bt}$ is independent of the signal. The other terms
involve a quadratic form along the trajectory and its integral
against a nonnegative kernel.

\subsection{Pointwise comparison and the optimal exponent}

We allow any symmetric matrix $M$ in place of $I_n+C_G$ and two
possibly different decay rates. Set
\begin{equation}\label{eq:arrow}
   B(p)=\begin{pmatrix}-aI&Mp\\p\tr&-b\end{pmatrix},
   \qquad a\ge b>0,\qquad h=\min_{p\in\Delta_n}p\tr Mp .
\end{equation}
Write $p_*$ for any minimizer. A Schur complement gives
\begin{equation}\label{eq:char}
 \det(zI-B(p))=(z+a)^{n-1}\big((z+a)(z+b)-p\tr Mp\big).
\end{equation}
Thus a Hurwitz mixture exists exactly when $h<ab$. To prove that
this condition is necessary for switching, we need only consider
$h\ge ab$. The rate comparison holds more generally for $h\ge0$.

\begin{prop}\label{prop:comparison}
Suppose $h\ge0$. Starting from $(x,y)=(0,1)$ under $B(p(t))$,
for every measurable $p(t)\in\Delta_n$ we have
\begin{equation}\label{eq:point}
   y(t)\ge y_*(t)>0\qquad(t\ge0),
\end{equation}
where the star denotes the trajectory for the constant $p_*$.
The optimal free exponent is
\begin{equation}\label{eq:opt}
   \lambda=s(B(p_*))=\tfrac12\big(-a-b+\sqrt{(a-b)^2+4h}\big).
\end{equation}
For arbitrary symmetric $M$ the free stabilization criterion is $h<ab$.
\end{prop}

\begin{proof}
We first express $x=Mz$, taking $\dot z=-az+p(t)y$, $z(0)=0$.
This identity follows by uniqueness and requires no inverse of $M$.
Write $r=\one\tr z$, $q=z\tr Mz$. By symmetry,
\[
   \dot q=-2a q+2yp\tr Mz,\qquad
   (y^2-q)'=-2b(y^2-q)+2(a-b)q
\]
almost everywhere. Integration yields
\begin{align}
  r(t)&=\int_0^t e^{-a(t-s)}y(s)\,ds,\label{eq:mass}\\
  y(t)^2&=e^{-2bt}+q(t)+2(a-b)\int_0^t e^{-2b(t-s)}q(s)\,ds .
       \label{eq:energy}
\end{align}
Up to and including a possible first zero of $y$, we have
\[
       z(t)=\int_0^t e^{-a(t-s)}p(s)y(s)\,ds\ge0 .
\]
If $z\ne0$, then $z/r\in\Delta_n$, so $q\ge hr^2\ge0$.
The bound holds also for $z=0$. Equation~\eqref{eq:energy}
excludes a first zero. For the constant choice $z_*=p_*r_*$, so
$q_*=hr_*^2$.

On $[0,T]$ let $c=\min y/y_*>0$. Then $r\ge c r_*$ by
\eqref{eq:mass}, and $q\ge c^2q_*$. By \eqref{eq:energy},
\[
      y(t)^2\ge c^2 y_*(t)^2+(1-c^2)e^{-2bt}.
\]
At a minimizing time this implies $c\ge1$, proving \eqref{eq:point}.

For the constant control $p_*$ the pair $(r_*,y_*)$ solves
\[
    \dot r_*=-ar_*+y_*,\qquad \dot y_*=hr_*-by_*,
    \qquad (r_*(0),y_*(0))=(0,1).
\]
For $h>0$ let $\lambda_+>\lambda_-$ be the roots of the quadratic
factor $(z+a)(z+b)-h$ in \eqref{eq:char} at $p_*$. The coefficient
of $e^{\lambda_+t}$ in $y_*$ is
$(-b-\lambda_-)/(\lambda_+-\lambda_-)>0$.
If $h=0$, then $y_*=e^{-bt}$. This gives the lower bound in
\eqref{eq:opt}. The constant choice gives equality, also for the
listed infimum by Proposition~\ref{prop:period}. Finally $h<ab$
always supplies a Hurwitz matrix by \eqref{eq:char}, even if $h<0$.
When $h\ge ab$, \eqref{eq:opt} excludes stabilization.
\end{proof}

For the graph matrices we can evaluate the quadratic minimum
explicitly. We count each edge of the complementary graph once.

\begin{proof}[Proof of Theorem~\ref{th:A}]
For $M=I_n+C_G$ and $a=1$, the Motzkin--Straus theorem
\cite[Theorem~1]{MS} on the complement gives
\begin{equation}\label{eq:ms}
 h=1-2\max_{p\in\Delta_n}\sum_{\{i,k\}\in E(\overline G)}p_i p_k
   =1/\alpha(G).
\end{equation}
Indeed the clique number of $\overline G$ is $\alpha(G)$, and
uniform mass on such a clique gives equality. By
Proposition~\ref{prop:comparison}, strict stabilization is equivalent
to $1/\alpha(G)<1/(j-1)$, or $\alpha(G)\ge j$ by integrality.
At $\alpha(G)=j-1$ the quadratic factor $(z+1)(z+b)-h$
has roots $0$ and $-1-b$. Solving for $y_*$ in this case gives
\[
               y(t)\ge y_*(t)=\frac{1+b e^{-(1+b)t}}{1+b}.
\]
The graph and $j$ specify the list in polynomial time. Independent
Set is NP-complete by complementing Clique
\cite[Main Theorem, problem~3]{Karp}. Independent Set instances
with $j<2$ or $j>n$ are trivial. Within the indicated range,
$j$ independent vertices certify a positive answer. Both $G$ and
$j$ can also be read off the list in \eqref{eq:graph}.
\end{proof}

The same complexity holds throughout the symmetric class, even though
a general quadratic minimizer need not be uniform on its support.

\begin{cor}\label{cor:symmetric}
For rational data in \eqref{eq:arrow}, both the constant choice and
the free switching problems are NP-complete.
\end{cor}

\begin{proof}
Let $S$ be the support of a minimizer. Differentiation along the
directions $e_i-e_k$, $i,k\in S$, gives a solution of
\[
          v\ge0,\quad \one\tr v=1,\quad M_{SS}v=c\one .
\]
Any two solutions satisfy $c=(v')\tr M_{SS}v=c'$ by symmetry, so
$c=h$. This nonempty bounded rational polytope has a vertex with
polynomial bit length by Cramer's rule. Its extension by zero is a
short witness to $h<ab$ on positive inputs. Both problems are
NP-hard by Theorem~\ref{th:A} and the equivalence of the two
criteria on the graph instances \eqref{eq:graph}.
\end{proof}

\subsection{Listed periods and the cost of a minimum dwell}

An independent set of the required size gives a short stabilizing
period using only listed matrices. Attaining the optimal exponent
is a separate question.

\begin{cor}\label{cor:j}
If $\alpha(G)\ge j$, a shortest stabilizing listed period in number
of pieces has $j$ pieces. One can use the vertices of any independent
$j$-set in any order, each for $1/(16j^2(j-1))$ units of time.
\end{cor}

\begin{proof}
Put $M=I_n+C_G$. Let $S$ be the set of distinct vertices used
by a stabilizing listed period. The coordinates indexed by $S$ and the last
coordinate form an autonomous subsystem for $G[S]$ with the same
$b$. It too must be stable. By Proposition~\ref{prop:comparison}
and \eqref{eq:ms}, $1/\alpha(G[S])<b$. Thus $|S|\ge\alpha(G[S])\ge j$,
and each vertex in $S$ requires at least one piece. Conversely let $p$ be uniform on the
chosen $j$-set and put
\[
    c=(b-1/j)/2,\qquad d_0=\binom{Mp+c\one}{1},\qquad T=c/8 .
\]
Then $B(p)d_0=-c\one$, $d_0>0$ and $\norm{d_0}_\infty\le5/4$.
For the specified period of duration $T$ with transition $W$,
$\int_0^T A(t)\,dt=TB(p)$. Since $\norm{B(e_i)}_\infty\le2$,
the single-interval estimate in the proof of
Proposition~\ref{prop:period} gives
$\norm{W-I-TB(p)}_\infty\le 2T^2e^{2T}$.
As $2T\le1/16$, we obtain
\[
 Wd_0\le d_0-cT\one+\tfrac52 e^{2T}T^2\one<d_0 .
\]
Here $e^{2T}\le16/15$. Each flow is nonnegative, as is seen by
adding a scalar matrix to the generator before exponentiating.
Thus $W$ contracts in the norm $\max_i|x_i|/(d_0)_i$.
\end{proof}

Even on a maximum independent set, the duration of each hold matters
for the rate. Let $\lambda_\Delta$ be the optimal listed exponent
with minimum dwell $\Delta$.

\begin{prop}\label{prop:dwell}
For each graph instance with $\alpha(G)\ge2$ there exist $c,C>0$
such that
\[
         c\Delta^2\le\lambda_\Delta-\lambda\le C\Delta^2
                         \qquad(0<\Delta\le1).
\]
In free time, with no positive minimum dwell prescribed, there
exists a listed signal with finitely many switches on each bounded
interval such that $\norm{\Phi_A(t,s)}\le K e^{\lambda(t-s)}$
for all $t\ge s\ge0$ and some $K$.
\end{prop}

\begin{proof}
We give a lower bound on the loss in each hold and then construct
periods whose first two orders agree with the constant flow.

\textbf{Step 1. Growth after shifting by $\lambda$.}
Set $\alpha=\alpha(G)$, $h=1/\alpha$, $u=1+\lambda$ and
$v=b+\lambda$. Then $u\ge v>0$ and $uv=h$. Let $M=I_n+C_G$ and take $p_*$ uniform
on a maximum independent set. The vector $d_*=(Mp_*,u)$ is strictly
positive by maximality, and $B(p_*)d_*=\lambda d_*$. After removing
$e^{\lambda t}$ from the trajectory starting at $d_*$, write the
state as $(Mz,y)$, where
\[
    \dot z=-uz+py,\quad \dot y=p\tr Mz-vy,\qquad (z(0),y(0))=(p_*,u).
\]
Positivity gives $z\ge0$, $y>0$. As in \eqref{eq:energy}, with
$r=\one\tr z$, $q=z\tr Mz$ and $w=y^2-q$ we have
\[
 q\ge hr^2,\qquad \dot w=-2vw+2(u-v)q,\qquad w(0)=u(u-v).
\]
Put $g=\sqrt w$, $\omega=\sqrt{1-v/u}$, $H=r+\omega g/(2v)$.
For $u>v$, $g>0$ and
$\dot g+2vg=vg+(u-v)q/g\ge2uv\omega r$. The inequality still
holds for $u=v$ since $g=\omega=0$. Using $\dot r=y-ur$ and
$v^2/h+\omega^2=1$ gives
\begin{equation}\label{eq:H}
 \dot H\ge y-vr-\omega g\ge y-\sqrt{hr^2+g^2}
             \ge(q-hr^2)/(2y).
\end{equation}

\textbf{Step 2. Accumulation over holds.}
On a hold of length $l\le1$ with $p=e_i$, start the clock at zero
and denote initial values by $z_0,y_0$. Then
$z(t)=e^{-ut}(z_0+a(t)e_i)$ with $a'(t)=e^{ut}y(t)\ge y_0$
and $a(0)=0$. The quadratic
\[
      F(x)=(z_0+xe_i)\tr(M-h\one\one\tr)(z_0+xe_i)
\]
is nonnegative on $x\ge0$ and has leading coefficient $1-h>0$.
At its minimum $x_0$ on the half-line we get
$F(x)\ge(1-h)(x-x_0)^2$ for $x\ge0$. By the variance identity,
\[
 \int_0^l(q-hr^2)\,dt
 \ge\frac{e^{-2u}(1-h)}{2l}\int_0^l\!\int_0^l
                      (a(t)-a(s))^2\,ds\,dt
 \ge \frac{e^{-2u}(1-h)}{12}y_0^2 l^3.
\]
Since $M_{ik}\le1$, $\dot y\le r\le y/\sqrt h$.
Hence $y(t)\le e^{1/\sqrt h}y_0$ on this hold.
Also $H\le(h^{-1/2}+\omega/(2v))y$. Integrating \eqref{eq:H}
gives $H(l)\ge(1+c_0l^3)H(0)$ with $c_0>0$ independent of the hold.
By time $T$ we may subdivide the holds into at most
$N\le1+T/\Delta+T$ intervals of lengths $l_i\le1$. Consequently
\[
 \log(H(T)/H(0))\ge\log(1+c_0)\sum_i l_i^3
                     \ge\log(1+c_0)T^3/N^2 .
\]
As $H$ is bounded above by a constant times $y$, division by $T$
and passage to the limit give
$\lambda_\Delta-\lambda\ge\log(1+c_0)\Delta^2/(1+\Delta)^2$.

\textbf{Step 3. A symmetric order of the holds.}
Use each of the $\alpha$ selected modes in order and then in reverse,
for $T/(2\alpha)$ per occurrence. The product $X(T)$ satisfies
$X'(0)=B(p_*)$ and $X(-T)X(T)=I$. Thus $X''(0)=B(p_*)^2$.
Since $e^{T B(p_*)}$ is entrywise nonnegative and maps $d_*$
to $e^{\lambda T}d_*$, its operator norm for the weighted
maximum norm defined by $d_*$ equals $e^{\lambda T}$.
By Taylor's formula on $[0,2\alpha]$,
\[
                \norm{X(T)}_{d_*}\le e^{\lambda T+C_0 T^3}.
\]
Taking $T=2\alpha\Delta$ proves the upper bound. For the free-time
assertion concatenate cycles with $T_k=k^{-1/2}$. The holds shrink
to zero, but $\sum_k T_k=\infty$, so switching is locally finite.
Since $\sum_k T_k^3<\infty$, the shifted products over complete
cycles are uniformly bounded. Any interval $[s,t]$ also meets at
most two incomplete cycles, whose shifted transitions are bounded
because their lengths are at most one. This gives the stated bound.
\end{proof}

\section{The complexity of a constant choice}\label{sec:constant}

For the graph matrices, the weights enter \eqref{eq:char} only
through a quadratic form. To treat general polytopes we use longer
directed cycles through a common vertex. These allow us to represent
polynomials of higher degree with nonnegative edge weights.

\begin{prop}\label{prop:static}
Existence of a Hurwitz convex combination is $\er$-complete. Hardness
holds for Metzler matrices with all diagonal entries $-1$.
\end{prop}

\begin{proof}
For membership, put $B=\sum p_i A_i$, $p\in\Delta_m$. A symmetric
$H$ with $H\succ0$ and $-B\tr H-HB\succ0$ exists exactly when
$B$ is Hurwitz. Necessity follows by integrating
$e^{tB\tr}e^{tB}$ from zero to infinity, and sufficiency by testing
on complex eigenvectors. Both definite inequalities have
polynomial-size existential descriptions using triangular Cholesky
factors with positive diagonal.

For hardness we use \cite[Proposition~2.6 and Lemma~2.8]{SS} in
the arXiv numbering. Given an integer polynomial $f$ of degree at
most six, deciding $\exists x\in\R^n,\ f(x)<0$ is $\er$-complete.
On the simplex in variables $p=(t,u,v)$ of length $2n+1$ let
\[
            F(p)=t^6 f((u-v)/t)
\]
with its polynomial extension to $t=0$. A witness $x$ gives a
witness by normalizing $(1,x^+,x^-)$, where $x=x^+-x^-$.
Conversely, negativity persists at a point with $t>0$ by continuity.

Choose an integer $K$ strictly larger than the largest absolute
coefficient of $F$, and positive. In
\begin{equation}\label{eq:poly}
       g(p)=(\one\tr p)^6+F(p)/K
           =\sum_\nu c_\nu p_{i_1(\nu)}\cdots p_{i_6(\nu)}
\end{equation}
every monomial of degree six has positive rational coefficient.
Construct a matrix $W(p)$ with one central vertex and a directed
cycle of length six through it for each monomial. The five
intermediate vertices on each cycle are private to that cycle.
Going out from the center, the weights are $c_\nu p_{i_1(\nu)}$,
then $p_{i_2(\nu)},\ldots,p_{i_6(\nu)}$. An edge from $j$ to $i$
contributes to entry $(i,j)$.

For any nonzero eigenvalue $z$, propagation along each cycle
determines the intermediate entries of an eigenvector from its
central entry, which must be nonzero. The equation at the center
is $z^6=g(p)$. Conversely the positive sixth root gives an
eigenvector by the same recursion. Thus
\[
    s\left(\sum_i p_i(W(e_i)-I)\right)=g(p)^{1/6}-1 .
\]
The right side is negative exactly when $F(p)<0$ on the simplex.
All expansions, the graph size and the bit lengths are polynomial
in the input size since the degree is fixed.
\end{proof}

Fixing either the list length or the matrix dimension gives a
polynomial-time test. We will also use this fact in the planar
algorithm.

\begin{prop}\label{prop:fixed}
For fixed $m$ or fixed $d$ the problem in Proposition~\ref{prop:static}
is in polynomial time.
\end{prop}

\begin{proof}
With $m$ fixed let $U,V$ be the real and imaginary parts of
$\det((x+\mathrm i y)I-\sum p_j A_j)$. Use the sentence
\[
    \exists p\in\Delta_m\ \ \forall x,y\in\R\quad
                         x<0\ \lor\ U^2+V^2>0 .
\]
Both $U$ and $V$ have degree at most $d$ and can be computed by
interpolation on $\{0,\ldots,d\}^{m+2}$. The grid size is polynomial
and determinant bounds after clearing denominators give polynomial
bit lengths for the evaluations and the interpolation system.
Renegar's fixed-variable bound as stated in \cite[Theorem~2]{AOW}
decides a real polynomial sentence with bounded total number of
variables in polynomial time in its expanded encoding. If $d$ is
fixed, Carath\'eodory's theorem in $\R^{d^2}$ permits enumeration
of all sublists of size at most $d^2+1$, to which the first argument
applies.
\end{proof}

\section{Two pieces per period}\label{sec:two}

In a two-piece period we can use the second piece to test a single
matrix coefficient of the first transition. The test relies on a
rank-one limit. If the coefficient is at least one for every product
of the other flows, no number of pieces suffices for stabilization.
We use this argument again for noncommuting generators in
Section~\ref{sec:five}.

\subsection{A scalar criterion from a rank-one limit}

Let $D_i$ be a finite list of generators and add
\begin{equation}\label{eq:return}
      C=b(R-I),\qquad R=uf,\qquad fu=1,\qquad b>0 .
\end{equation}
We call $C$ the return generator. For a word $X$ using only
the $D_i$, the gain $fXu$ is the coefficient of $u$ in $RXu$.
Idempotence and rank one give
\begin{equation}\label{eq:id}
 e^{tC}=e^{-bt} I+(1-e^{-bt})R,\qquad RXR=(fXu)R .
\end{equation}

\begin{lem}\label{lem:return}
Suppose $fXu\ge1$ for every word $X$ in the flows of the $D_i$
with arbitrary positive durations. Then $fWu\ge1$ for every
endpoint $W$ of a measurable signal in the enlarged hull.

Fix an admissible word $X$ in the flows of the $D_i$. If
$|fXu|<1$, then $e^{tC}X$ gives a stabilizing period for every
sufficiently large admissible return time $t$, with all durations
in $X$ unchanged.

In free time, suppose a word $X$ in the flows of the $D_i$
satisfies $fXu<1$. Let $X_\theta$ be the word obtained by
multiplying all durations in $X$ by $\theta$. Then
$|fX_\theta u|<1$ for some $0<\theta\le1$, so $e^{tC}X_\theta$
gives a stabilizing period for all sufficiently large $t$.

Suppose an admissible endpoint $X$ of finite duration $T$ satisfies
$fXu=0$. Here $X$ may already involve the return, including as
a component of a convexified hold. If we may append arbitrarily
long returns and repeat the resulting period, then $\lambda\le-b/2$.
\end{lem}

\begin{proof}
Expand every return by \eqref{eq:id}. After evaluation between $f$
and $u$, each summand before weighting is a product of scalars
$fX_j u$, one from each block separated by a surviving $R$. Empty
blocks contribute one. This proves the lower bound by convexity
and then \eqref{eq:error}. The same expansion works for listed
constrained words if one assumes the bound only for the corresponding
listed durations, since deleting returns leaves admissible holds.

For the fixed word $X$, continuity of the spectral radius gives
\[
       \lim_{t\to\infty}\rho(e^{tC}X)=\rho(RX)=|fXu| .
\]
Hence a sufficiently long return works if $|fXu|<1$ and fails
if $fXu<-1$.

Now suppose $fXu<1$ and time is free. We may take $\theta=1$ if
$|fXu|<1$. In the remaining case $fXu\le-1$, the map $\theta\mapsto fX_\theta u$ extends
continuously to $[0,1]$ with $X_0=I$. Since $fu=1$, it vanishes
at some $\theta\in(0,1)$. We apply the preceding limit to $X_\theta$.

For the last assertion we use only the identity
$(RX)^2=(fXu)RX=0$, which holds regardless of how $X$ was obtained.
Consequently
$\norm{(e^{tC}X)^2}\le K_X e^{-bt}$ by expansion, with $K_X$
independent of $t$. Taking $t$ to infinity in
$\log(K_X e^{-bt})/(2(T+t))$ proves the exponent bound.
\end{proof}

When the $D_i$ commute, $X=\exp(\sum_i t_iD_i)$, where $t_i$
is the total time spent in mode $i$. Unless all these times vanish,
the product is a single convexified hold with weights
$t_i/\sum_j t_j$. If stabilization is possible in free time,
some word satisfies $fXu<1$ by the first assertion of
Lemma~\ref{lem:return}. After rescaling its durations if necessary,
we obtain a stabilizing period consisting of one convexified hold
and a return. The individual times can still vary independently.

We add one coordinate to ensure that every off-diagonal entry is
positive. This construction also works for noncommuting lists.

\begin{construction}\label{con:lift}
Given rational matrices $L_i$ of order $r$, a rational column $v$ and a rational row
$\ell$ with $\ell v=0$, take, in auxiliary coordinates,
\begin{equation}\label{eq:lift}
  D_i=0\oplus(L_i-aI),\quad
  u=\binom{1}{\eta v},\quad f=(1,\eta\ell),\quad C=uf-I .
\end{equation}
In physical coordinates conjugate all generators by
$S=[\one,e_1-e_{r+1},\ldots,e_r-e_{r+1}]$, using $B\mapsto SBS^{-1}$.
For all sufficiently large positive integers $a$ and sufficiently
small positive rational $\eta$ the generators are strictly Metzler
and $Su,fS^{-1}$ are strictly positive.
\end{construction}

Indeed $Se_1e_1\tr S^{-1}=\one\one\tr/(r+1)$, so the contribution
of $0\oplus(-aI)$ to each off-diagonal entry is $a/(r+1)$.
At $\eta=0$ the column and row become $\one$ and $\one\tr/(r+1)$.
All choices can be made by rational entry bounds.

For a word $Z$ in the flows of the $L_i$ of total duration $T$,
the corresponding word $X$ in the $D_i$ satisfies
\begin{equation}\label{eq:gain}
                      fXu=1+\eta^2 e^{-aT}\ell Z v .
\end{equation}
The gain $fXu$ is strictly positive, as is seen in physical
coordinates. Its position relative to one is determined by
$\operatorname{sgn}(fXu-1)=\operatorname{sgn}(\ell Zv)$.
When only $\ell$ varies, replacing it by
$\ell/(1+\sum_j|\ell_j|)$ preserves this sign for every $Z$.
The normalized rows are bounded, so we can choose $a,\eta$ uniformly.

The next example shows how two modes can stabilize a system even
when no constant mixture works, and why the allowed times matter.

\begin{example}
Take $D=0\oplus\left(\begin{smallmatrix}-4&-1\\1&-4\end{smallmatrix}\right)$,
$u=(1,1/4,0)\tr$, $f=(1,0,1/4)$ and $C=uf-I$.\label{ex:sine} The physical pair is
\[
  \frac13\begin{pmatrix}-7&2&5\\6&-9&3\\1&7&-8\end{pmatrix},
  \qquad
  \frac1{16}\begin{pmatrix}-11&10&5\\4&-8&4\\3&6&-13\end{pmatrix}.
\]
Here $fe^{tD}u=1+e^{-4t}\sin(t)/16$. Thus $t=3\pi/2$ and a long
return suffice. On a listed grid of step $\pi$ all evaluations
equal one and stabilization fails. For $0<p<1$ the mixture
$(1-p)D+pC$ has a positive eigenvalue. Indeed
\[
     p f((z+p)I-(1-p)D)^{-1}u
\]
is continuous for $z\ge0$, tends to zero at infinity and at zero is
$1+p(1-p)/(16((p+4(1-p))^2+(1-p)^2))>1$. When this scalar equals
one, the inverse in the expression applied to $u$ is an eigenvector
of the mixture with eigenvalue $z$. Both endpoints of the segment
have spectral abscissa zero.
\end{example}

\subsection{Detecting integers by a strict inequality}

The sine in Example~\ref{ex:sine} can also test whether a duration
is close to a multiple of $\pi$. With several durations, a small
rounding error in a large variable can produce a large error in
a polynomial. We use a bound on this change to weight the residuals.

Fix a computably enumerable complete set $E\subseteq\N$, for instance
the input numbers accepted by a universal machine. We use the
Davis--Putnam--Robinson--Matiyasevich theorem in the form
\cite[Theorem~8.3]{DPRM}. Every computably enumerable relation on
natural numbers has a representation by a polynomial equation with
existential natural-number variables. Subtracting the two sides and
shifting the unknowns gives a fixed integer polynomial $P$ in a
parameter $e$ and $q$ unknowns such that
\begin{equation}\label{eq:dprm}
 e\in E\quad\Longleftrightarrow\quad
       P(e,n_1,\ldots,n_q)=0\ \text{for some }n_i\in\{1,2,\ldots\}.
\end{equation}
This choice determines the fixed sizes in the two-piece reduction.
The low-dimensional reduction in Sections~\ref{sec:digits}--\ref{sec:five}
uses a direct simulation instead.

Write $F_e(x_0,\ldots,x_q)$ for the homogenization in the unknowns
to a fixed degree $\nu\ge1$, so $F_e(1,n)=P(e,n)$. For nonnegative
variables $x_0,\ldots,x_q,y,y_1,\ldots,y_q$ put
\begin{equation}\label{eq:round}
\begin{split}
 B&=1+\sum_{i=0}^q x_i,\qquad
 L_e=1+\nu\,2^\nu\sum_\alpha |[x^\alpha]F_e|,\\
 H_e&=(100L_e B^{\nu+1})^2\bigg(\sum_{i=0}^q\sin^2 x_i
       +\big((x_0-3)(4-x_0)-y\big)^2\\
     &\hspace{40mm} + F_e(x)^2+\sum_{i=1}^q(x_i-1-y_i)^2\bigg).
\end{split}
\end{equation}
Here $[x^\alpha]$ denotes coefficient extraction. When $H_e<1$,
we round each $x_i$ to the nearest multiple $\pi n_i$ of $\pi$.
The slack terms ensure that $n_0=1$ and $n_i\ge1$ for $i>0$.

\begin{lem}\label{lem:round}
The inequality $H_e<1$ is feasible exactly when $e\in E$. In that
case $H_e=0$ is feasible with strictly positive variables.
\end{lem}

\begin{proof}
Given a solution of \eqref{eq:dprm}, we obtain $H_e=0$ by taking
$x_0=\pi$, $x_i=\pi n_i$, $y=(\pi-3)(4-\pi)$ and $y_i=\pi n_i-1$.
Conversely suppose $H_e<1$. All residuals have modulus less than
$\epsilon=(100L_eB^{\nu+1})^{-1}$.
Since $\sin t\ge2t/\pi$ on $[0,\pi/2]$, we have
$|x_i-\pi n_i|\le(\pi/2)|\sin x_i|\le2\epsilon$ for each $i$.
The slack inequalities imply $2<x_0<5$ and $x_i>1-\epsilon$ for
$i>0$, whence $n_0=1$ and $n_i\ge1$.

Both original and rounded coordinates are at most $2B$. Telescoping
a monomial of degree $\nu$ gives a change of at most
$2\epsilon \nu(2B)^{\nu-1}$. Therefore
\[
  |\pi^\nu P(e,n)|\le \epsilon+
        2\epsilon \nu(2B)^{\nu-1}\sum_\alpha|[x^\alpha]F_e|<1 .
\]
The polynomial value at the integer arguments is an integer, so it
vanishes.
\end{proof}

\subsection{Commuting flows for the real variables}

To realize the strict test in \eqref{eq:round} as a matrix
coefficient, we introduce one more nonnegative time $s$ and use
\begin{equation}\label{eq:coefficient}
                          s(H_e-1).
\end{equation}
The factor $s$ ensures vanishing at the origin, as required by
Construction~\ref{con:lift}.

\begin{proof}[Proof of Theorem~\ref{th:B}]
For one piece the period is stable exactly when its generator is
Hurwitz. Propositions~\ref{prop:static} and \ref{prop:fixed} give
the two bounds. For $k\ge2$ membership follows from
Corollary~\ref{cor:search}. We construct the reduction in two steps.

\textbf{Step 1. Matrix coefficients.}
Assign a separate time to each variable of \eqref{eq:coefficient}.
For a variable $t$ the coefficient $e_1\tr e^{tN}e_2=t$ uses
$N=e_1e_2\tr$ of order two. The coefficient
$e_2\tr e^{tJ}e_1=\sin t$ uses
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
In each representation all other time generators are zero. Constants
use dimension one. To multiply two coefficients use tensor products
of their rows and columns, with generator
$L_i\otimes I+I\otimes L'_i$ for time $i$. To add coefficients take
direct sums. These operations preserve commutation across the time
indices, and every generator has spectrum on the imaginary axis,
including possibly zero.

Expanding \eqref{eq:coefficient} in the variables and their sines
therefore gives $\ell_e\exp(\sum_i t_iL_i)v$ with fixed rational
$L_i,v$ and a rational row $\ell_e$. The finite collection of possible
monomials is fixed. All dependence on $e$ can be placed in their
coefficients in $\ell_e$, with bit length polynomial in the bit length
of $e$ for this fixed polynomial. At zero times $\ell_e v=0$.

\textbf{Step 2. The period.}
In Construction~\ref{con:lift} use the row
$\ell=\ell_e/(1+\sum_j|(\ell_e)_j|)$ as described after
\eqref{eq:gain}. This positive rescaling preserves the sign of
$\ell_e Zv$ for every $Z$ and allows a common choice of $a,\eta$.
The physical generators are strictly Metzler. The $D_i$ commute and
have spectral abscissa zero, as does the return. Only the return
varies. If $e\in E$, Lemma~\ref{lem:round} and $s>0$ give
$\ell Zv<0$ for the corresponding commuting product $Z$.
By positivity in physical coordinates and \eqref{eq:gain},
$0<fXu<1$. We can therefore combine the commuting holds into
one convexified hold and append a long return. If $e\notin E$,
every gain $fXu$ is at least one. Lemma~\ref{lem:return} excludes even
unrestricted measurable switching. This proves completeness and
the asserted agreement on the constructed family.
\end{proof}

For any fixed computable minimum dwell on convexified holds, the
same two-piece result follows because both $s$ and the return time
can be arbitrarily large. With listed controls in free time we
can expand the first hold into the individual commuting modes,
possibly using more than two pieces.

\section{The free switching problem in the plane}\label{sec:plane}

Example~\ref{ex:sine} gives a positive system of order three for
which switching succeeds and every constant mixture fails. In
dimension one the optimal exponent is the smallest generator. In
dimension two the test depends on whether we can complete a turn
in one direction. If so, the traces suffice. Otherwise we need only
test constant mixtures.

Let $Q_i(x)=\det[x\ \ A_ix]$. At a unit vector of angle $\theta$,
the angular velocity is $Q_i(x)$ in mode $i$. Consider the condition
\begin{equation}\label{eq:turn}
  \exists \sigma\in\{-1,1\}\quad\forall x\ne0\quad
                          \max_i \sigma Q_i(x)>0 .
\end{equation}
The choice of index may depend on the line. We use this freedom
to prescribe a switching word in advance along a single arc.

\begin{prop}\label{prop:plane}
For a real planar list the free exponent is
\[
  \lambda=
  \begin{cases}
      \tfrac12\min_i\trace A_i,&\text{if \eqref{eq:turn} holds},\\
      \min_{i,j,\,0\le p\le1}s((1-p)A_i+pA_j),&\text{otherwise}.
  \end{cases}
\]
The strict decision for rational input takes polynomial time.
\end{prop}

\begin{proof}
We prove the strict test first. A scalar shift preserves
\eqref{eq:turn} and subtracts the same scalar from both sides of
the asserted formula. Thus all strict thresholds determine the value.

\textbf{Case 1. Condition \eqref{eq:turn} holds.}
The determinant of a transition is the exponential of the integral
of the trace, so success requires some mode $A$ of negative trace.
If $A$ is Hurwitz it suffices. Otherwise its eigenvalues satisfy
$a\ge0>b$ and $a+b<0$. Follow the oriented projective arc from
the $a$-eigenline to the $b$-eigenline. A finite subdivision into
closed subarcs exists, on each of which one chosen mode has speed
bounded away from zero in the prescribed direction. Indeed, the
open sets of strict positivity in \eqref{eq:turn} cover the compact
arc. The traversal times define a finite word $W$ with $W_{11}=0$
in this eigenbasis. Consequently
\[
    \trace(We^{tA})=W_{22}e^{bt}\to0,\qquad
    \det(We^{tA})=\det(W)e^{(a+b)t}\to0 .
\]
For large finite $t$ both eigenvalues have modulus less than one.

\textbf{Case 2. Condition \eqref{eq:turn} fails.}
Assume a stabilizing signal exists. There are $x,y\ne0$ with
$Q_i(x)\ge0$ and $Q_i(y)\le0$ for all $i$. If the family has a common real invariant line, it is triangular
in a common basis. A stable period then gives a strictly negative
mean on both diagonals. The convex hull of the diagonal pairs
meets the open negative quadrant on a segment between two listed
points. Indeed, moving from the mean along $(-1,-1)$ reaches the
boundary there, and for a degenerate hull the assertion is immediate.

Otherwise $x,y$ are independent. Choosing the sign of $y$ so that
$\det[x\ \ y]>0$ gives a basis in which every $A_i$ is Metzler.
Indeed the off-diagonal entries in positions $(1,2)$ and $(2,1)$
are $-Q_i(y)/\det[x\ \ y]$ and $Q_i(x)/\det[x\ \ y]$, respectively.

For Metzler systems, Blanchini, Colaneri and Valcher
\cite[Definition~1 and Proposition~1]{BCV} prove that on the
nonnegative orthant an exponentially stabilizing state feedback
exists if and only if a single exponentially stabilizing switching
signal exists. Their signals are piecewise constant with finitely
many switches on each bounded interval. In dimension two they
prove that stabilization is equivalent to the existence of a
Hurwitz convex combination of at most two listed matrices
\cite[Theorem~1]{BCV}. Their Assumption~1
requires each mode to be irreducible, and the paragraph following
it describes the extension by perturbation.
We give a direct version of their crossing argument in the basis
just found, allowing individual modes to be reducible.

By Proposition~\ref{prop:period} a stable listed word exists.
We may take its matrix $W$ to be strictly positive. For each
off-diagonal position some mode has a positive entry there,
since otherwise a coordinate axis would be invariant. A product
using every mode for a positive time is therefore strictly positive
by nonnegativity and positive diagonals. Appending this product to
sufficiently many copies of the stable word preserves stability.

Let $x(t)$ start on the interior Perron eigenray of $W$. Both
coordinates stay positive, and $x(T)=\rho(W)x(0)$ at the end of
the period. Thus $q(t)=x_2(t)/x_1(t)$ returns to its initial value
and $g(t)=(\log x_1(t))'$ satisfies
$\int_0^T g(t)\,dt=\log\rho(W)<0$. On a hold of mode $i$ we have
$g(t)=g_i(q(t))$, where
\[
       g_i(q)=(A_i)_{11}+(A_i)_{12}q,\qquad
       \dot q=F_i(q)=(A_i)_{21}+(A_i)_{22}q-qg_i(q).
\]
By uniqueness, $q$ is constant or strictly monotone on each hold.
On a constant arc $g_i$ is the spectral abscissa since $(1,q)\tr$
is a strictly positive eigenvector. On each nonconstant arc change
variables from time to level, integrating from the lower to the
higher level in either direction of travel. Summing over these arcs
gives
\[
   \int_{\text{nonconstant arcs}}g(t)\,dt
       =\int_{\min q}^{\max q}\;
            \sum_{\text{crossings at }q}\frac{g_i(q)}{|F_i(q)|}\,dq .
\]
Each traversal contributes once, even for repeated uses of a mode.
Away from the finitely many endpoint levels there are as many
upward as downward crossings by periodicity of $q$. Thus
\[
        \sum_{\text{crossings at }q}\frac{F_i(q)}{|F_i(q)|}=0 .
\]
At such a level with crossings, index each crossing by $c$ and
write $i(c)$ for its mode. The weights proportional to
$1/|F_{i(c)}(q)|$ belong, after normalization, to the polytope
\[
         a_c\ge0,\qquad \sum_c a_c=1,\qquad
         \sum_c a_c F_{i(c)}(q)=0 .
\]
Every vertex has at most two positive entries, since there are
only two equality constraints. For any feasible weights the vector
$(1,q)\tr$ is an eigenvector of $\sum_c a_c A_{i(c)}$ with
eigenvalue $\sum_c a_c g_{i(c)}(q)$. This eigenvalue is the spectral
abscissa by a scalar shift and the Perron theorem. If no pair
admitted a Hurwitz mixture, this linear function of the weights
would be nonnegative at every vertex, hence also at the normalized
crossing weights. Multiplying by $\sum_c 1/|F_{i(c)}(q)|$ gives
a nonnegative integrand. Each constant arc would also contribute
a nonnegative amount, contradicting $\log\rho(W)<0$. Conversely
a Hurwitz mixture suffices by Proposition~\ref{prop:period}.

For each of the two signs in \eqref{eq:turn} we quantify over
the two real coordinates of $x$ and use a disjunction of $m$
quadratic tests. This takes polynomial time by the fixed-variable
bound in \cite[Theorem~2]{AOW}. Each of the $O(m^2)$ pair tests
takes polynomial time by Proposition~\ref{prop:fixed}.
\end{proof}

\section{Two planar product problems}\label{sec:digits}

In Case~1 of the proof of Proposition~\ref{prop:plane}, condition
\eqref{eq:turn} lets us choose a finite sequence of holds to
traverse a projective arc from one eigenline to the other.
We now use discrete products of planar matrices to encode
computations in a higher-dimensional system. We will not assume
that continuous holds have integer durations.

Write $u=(0,1)\tr$ and represent the line through $(x,y)\tr$
by $x/y$, with value $\infty$ for $y=0$. Starting from the line
of $u$, we ask two reachability questions. For the five-dimensional
part of Theorem~\ref{th:C} we ask whether a product reaches a
specified line. For the six-dimensional part and the separate gap
in Theorem~\ref{th:gap}, we need a strict sign change, so we ask
whether a product reaches a line in a small interval.
We write $M_w$ for a planar product, with no restriction on the
order or number of factors.

\begin{lem}\label{lem:planarinput}
The following reductions use rational planar matrices with eigenvalues
$1,D$, where $0<D<1$ is a fixed rational. Each list contains $\diag(1,D)$ and
$M_-=\left(\begin{smallmatrix}1&2(1-D)\\0&D\end{smallmatrix}\right)$
and preserves
\begin{equation}\label{eq:exterior}
                E_R=\{(x,y)\tr:x\ge R|y|\}
\end{equation}
for some fixed rational $R>2$.
\begin{enumerate}
\item There is a fixed list and a computable sequence of bounded
rational rows $f_n=(-\xi_n,1)$, $n\ge2$, for which
$\{n:\exists w,\ f_nM_w u=0\}$ is $\ce$-complete.
For an effective $B>1$ independent of $n$ and all nonempty words,
\begin{equation}\label{eq:height}
             f_nM_w u\ne0\quad\Longrightarrow\quad
                   |f_nM_w u|\ge B^{-|w|}.
\end{equation}
\item For a fixed universal machine with a $\ce$-complete acceptance
set, $D$ is fixed independently of the input and of $\delta$.
Given any machine input and any rational $0<\delta\le1/2$, we can
compute a list whose length is bounded independently of both.
If the machine accepts the input, some product takes the line
$0$ to $\delta$. If it never accepts,
including when it runs forever, every product takes the line $0$
to $0$ or outside $(-2,2)$. For a fixed input
the only letter depending on $\delta$ is affine on the projective
coordinate, with a formula regular also at $\delta=0$.
\end{enumerate}
\end{lem}

The equality test in Lemma~\ref{lem:planarinput}(1) alone would
not give the separation required in part~(2). In both constructions
we choose $D$ small enough to separate the instructions in the
usual distance on the real line. In part~(2) we will need to let
$\delta$ tend to zero with the machine input held fixed.

\subsection{Integers as distances between successive digits}

For a formal variable $P$ write
\begin{equation}\label{eq:code}
 z(n)=\frac{P^{n-1}}{1-P^n},\qquad
 T_a(z)=\frac{z}{1+az}.
\end{equation}
In the series for $z(n)$ successive ones are spaced $n$ positions
apart. A digit is the constant coefficient of the current series.
For instance, deleting $n-1$ zeros by dividing by $P$ and then
deleting a one by subtracting one and dividing by $P$ restores
$z(n)$. The transformations $T_a$ with $P\mid a$ leave a digit
unchanged and allow us to change the later digits.

Both reductions use the same finite computation, adapted from
the periodic representation in \cite[Sections~5--6]{Q} and the
two transfers in \cite{Four}. In Appendix~\ref{sec:program} we
construct the instruction graph from finite routines. We need
bounds on the intermediate digits even on branches that fail
before completing an instruction.

\begin{lem}\label{lem:program}
There is a fixed finite directed graph with a start vertex and a
terminal vertex without exits. A state consists of a vertex and a
power series $z$. Each edge requires a digit $e$ and acts by
\begin{equation}\label{eq:edge}
                z\longmapsto T_b\left(\frac{T_a(z)-e}{P}\right),
                \qquad a,b\in P\mathbb Z[P].
\end{equation}
A path is legal if each required digit is the current one. Starting
at $z(1)$, all legal terminal values are $z(n)$ for $n\ge2$, and
it is $\ce$-complete to test whether a specified $z(n_*)$ is among
them. Every digit on a legal prefix, including the next digit at a
failed test, is in $\{-3,-2,\ldots,3\}$. The series at these vertices
have representations $N(P)/Q(P)$ with integer coefficients,
$Q(0)=1$, and an effective uniform bound on the sums of absolute
coefficients of $N,Q$.
\end{lem}

Specializing to sufficiently small positive $P$ therefore gives
$z=e+O(P)$ whenever the formal digit is $e$, uniformly in all
prefixes. Indeed $|Q(P)-1|$ and $|N(P)-N(0)|$ are at most a fixed
constant times $P$. This uniformity is needed because the length of
a successful computation is unbounded.

For Lemma~\ref{lem:planarinput}(1) we leave the terminal vertex
unchanged. In Lemma~\ref{lem:planarinput}(2) we compare the
terminal code with the required code before allowing one last map.
At the former terminal vertex the first move replaces $z$ by
$(z+z(n_*))/P$. It deletes a zero since $n,n_*\ge2$.
We then read and delete zero or more further digits $0$ followed
by a single digit $2$, which takes us to a new vertex.
The first nonzero coefficient of the sum occurs at degree
$\min(n,n_*)-1$. It is one if the indices differ and two otherwise.
In the latter case the completed scan leaves $2z(n_*)$.
The uniform coefficient bound persists by using the common
denominator $(1-P^n)(1-P^{n_*})$. This comparison requires no
knowledge of the index $n$ at which a path arrived.

\subsection{Removing all restrictions on the order of the letters}

We now implement the graph with matrices that may occur in any
order. Each matrix has an intended input position on the real
line. If we apply it outside a neighborhood of that position, the
image lies too far away for any subsequent product to bring it back.
To prescribe rational eigenvalues we split each edge into four steps.

Take $P=D^4$ for a sufficiently small positive rational $D$.
Associate to each ordinary vertex $i$ a shift $s_i$, for instance
$10i+10$ for $i\ge0$. Its physical coordinate is $s_i+z$.
The positions $s_i+e$ for all possible signed digits are distinct
and outside $[-4,4]$. For an edge $(a,e,b)$ from $i$ to $j$, start
with $z_0=z$ and set
\begin{equation}\label{eq:four}
 z_r=T_{\beta_r}\left(\frac{T_{\alpha_r}(z_{r-1})-d_r}{D}\right),
 \qquad
 \begin{array}{c|rrrr}
 r&1&2&3&4\\ \hline
 d_r&e&0&0&0\\
 \alpha_r&a&-D&-2D&-b/D\\
 \beta_r&D&2D&b/D&b .
 \end{array}
\end{equation}
Since $\alpha_{r+1}=-\beta_r$, the composition is
\eqref{eq:edge}. On legal prefixes $T_a(z)-e=O(D^4)$ and hence
$z_r=O(D^{4-r})$ for $1\le r\le3$, uniformly. Each intermediate
step is meant to read zero.

For clarity we derive the intermediate coordinate choices. In a
single step write the input as $x=s+wz$ and the output as
$x'=s'+w'z'$. Take $w'=w H^2$ with $H>0$.
In coordinates translated by $s$ at both ends, a matrix for the map,
before scalar normalization, is
\begin{equation}\label{eq:chart}
 \begin{pmatrix}w'&s'-s\\0&1\end{pmatrix}
 \begin{pmatrix}
  1-\alpha d&-d\\ D\alpha+\beta(1-\alpha d)&D-\beta d
 \end{pmatrix}
 \begin{pmatrix}1&0\\0&w\end{pmatrix},
\end{equation}
where $\alpha,d,\beta$ are the parameters of the step. Its
determinant is $Dw^2H^2$. For eigenvalues $wH,DwH$ we require
trace $(1+D)wH$, or
\begin{equation}\label{eq:shift}
 \frac{s'-s}{w}
   =\frac{(H-1)(D-H)+d(H^2\alpha+\beta)}
          {D\alpha+\beta(1-\alpha d)} .
\end{equation}
We use this formula on the first three steps. On the fourth the
denominator vanishes, $d=0$ and $H=1$ gives the required trace
for any final shift. Dividing \eqref{eq:chart} by $wH$ and undoing
the translation gives the physical matrix.

The initial chart has parameters $(s,w)=(s_i,1)$. For two
positive integers $r_0,t_0$ associated to this edge take
\[
 H_1=1+Dr_0,\quad H_3=1+D^2t_0,\quad
 H_2=(H_1 H_3)^{-1},\quad H_4=1 .
\]
Then $w=1+O(D)$ at every step. Since $\prod_{r=1}^4 H_r=1$,
the final chart has $(s,w)=(s_j,1)$.
The first three denominators in \eqref{eq:shift}, divided respectively
by $D,D,D^2$, have constant terms $1,2,-2$. The three intermediate
shifts therefore have limits
\begin{equation}\label{eq:positions}
 s_i+e-r_0,\qquad s_i+e-r_0/2,\qquad
 s_i+e-r_0/2+t_0/2 .
\end{equation}
We choose the integers successively so that these limits are outside
$[-4,4]$ and distinct from each other and from every reserved position
on every edge. Only finitely many choices are forbidden at each stage.
An intermediate chart belongs to just one edge.

The initial affine action is $x\mapsto s_{\rm start}+z(1)+x/D$.
We include $\diag(1,D)$, which fixes zero, and $M_-$, which
fixes $-2$. For the extra addition and division in
Lemma~\ref{lem:planarinput}(2) we use four affine steps in translated
coordinates, first $z\mapsto(z+z(n_*))/D$, then three divisions
by $D$, with fresh intermediate shifts spaced apart as before.
The subsequent deletions of digits $0$ and $2$ use \eqref{eq:four}.
At the new vertex of shift $s'$ the last action is
\begin{equation}\label{eq:release}
               x\longmapsto \delta+(x-s'-2z(n_*))/D .
\end{equation}
Every affine action of slope $1/D$ uses a matrix of diagonal
$(1,D)$ and bottom left entry zero.

For a step of \eqref{eq:four}, the intended position $\xi$ is
the limiting source shift at $D=0$ plus the digit $d_r$.
For the four affine steps of the comparison and for
\eqref{eq:release} it is the source shift. The initial action and
$\diag(1,D)$ have position zero, and $M_-$ has position $-2$.
With these choices each physical matrix satisfies
\begin{equation}\label{eq:address}
           M=\begin{pmatrix}1&-\xi\\0&0\end{pmatrix}+O(D).
\end{equation}
This follows from \eqref{eq:chart} since the leading bottom row
vanishes and $w,w',H\to1$. For \eqref{eq:release} we use
$z(n_*)=O(D^4)$ uniformly. The finitely many other nonconstant
chart formulas are rational functions regular at zero after
cancellation of the specified powers of $D$.

Choose $R$ larger than twice the maximum of $2$ and all absolute
positions. Enlarge it to contain all correct intermediate values
strictly between $-R$ and $R$ before the final action.
For $(1,y)\tr$ in the compact section $x=1$ of $E_R$, the
leading matrix in \eqref{eq:address} gives $(1-\xi y,0)\tr$
with $1-\xi y>1/2$. Thus the image lies in the interior of
$E_R$, and so does the image under the actual matrix for all
sufficiently small $D$. On the other hand,
on a bounded input line $(x,1)\tr$ with $|x|\le R$ and
$|x-\xi|\ge\epsilon>0$, the output has first component bounded
away from zero and second component $O(D)$. Its line belongs to
the projective image of $E_R$, irrespective of the sign of the
first component.

Take $\epsilon$ less than half the minimum spacing between distinct
positions and less than one. On a legal prefix the physical input lies within
$O(D)$ of its position, by Lemma~\ref{lem:program},
\eqref{eq:four} and \eqref{eq:positions}. At an ordinary vertex
the matching matrices encode exactly the edges that read the actual
digit. At an intermediate vertex there is just one continuation.
At zero the initial action and repetitions of the diagonal are
allowed. Before a successful final action, any use of $M_-$ is
a wrong choice. Thus the first wrong choice sends the line into
the invariant exterior, even if it occurs partway through an
instruction. All the smallness bounds are effective. We can bound
the remainders by polynomial coefficient sums and try successively
smaller dyadic $D$ until the finitely many strict bounds hold.
These estimates are uniform in $n_*$ and on $0\le\delta\le1/2$,
so the same $D$ works for all inputs and all allowed $\delta$.

\subsection{Separation from the limiting target}

To use the same gain per simulated letter for every target, we
need a lower bound on nonzero rational evaluations that is uniform
in the input. An estimate based only on the target denominator
would deteriorate as the denominator grows.

\begin{proof}[Proof of Lemma~\ref{lem:planarinput}]
\textbf{(1)}
Use the graph without the extra comparison. For terminal shift $s$ put
\[
          t_n=s+z(n),\qquad \xi_n=1/t_n,\qquad f_n=(-\xi_n,1).
\]
Only arrival at the terminal vertex can reach a line near $s$,
within the fixed separation neighborhood chosen above. Every such
arrival has coordinate $t_j$ for some $j\ge2$. The numbers $t_j$
decrease strictly to $s$ and never equal $s$. Thus the equality
test is precisely that of Lemma~\ref{lem:program}, and enumeration
of rational words gives membership.

Write $f_\infty=(-1/s,1)$ and $m=|w|\ge1$. There exists an effective
integer $H>1$ such that
\[
   \norm{M_wu}\le H^m,\quad |f_\infty M_wu|\ge H^{-m},
    \quad \norm{f_n-f_\infty}\le HP^n .
\]
Indeed the matrices have a common denominator and the rational
limiting target is never reached. Enlarging $H$ gives
$|f_n M_wu|\ge H^{-m-n}$ whenever the value is nonzero, because
$t_n$ has numerator and denominator of bit length $O(n)$.
Choose $b_0$ with $H^3P^{b_0}<1/2$. For $n\ge b_0m$ the error
from using $f_\infty$ is at most $H^{-m}/2$. For $n<b_0m$ use
$H^{-(1+b_0)m}$. Taking $B=\max(2H,H^{1+b_0})$ proves
\eqref{eq:height}.

\textbf{(2)}
Given the input, compute $n_*$ as in \eqref{eq:target} in the
proof of Lemma~\ref{lem:program}. The machine accepts the input
if and only if a legal path reaches the terminal vertex with
code $z(n_*)$. In that case the comparison succeeds and
\eqref{eq:release} gives $\delta$ exactly. If the machine never
accepts, no legal path completes the comparison. The initial line
stays at $0$ under repetitions of the diagonal. After the start
map, all legal positions lie outside $[-2,2]$. At any stage a
mismatch sends the line into the invariant exterior. The map
in \eqref{eq:release} is affine in $\delta$. The number of matrices
does not depend on the input, since $n_*$ occurs only in coefficients.
\end{proof}

These are computable reductions. Writing a target code in lowest
terms may take more than polynomial time in the original machine
input.

\section{Realizing planar words by projections in dimension five}
\label{sec:polygon}

Squaring the planar evaluation gives a nonnegative test for equality
and requires only the three independent entries of a symmetric
matrix of order two. We add two coordinates for a polygon and embed
the same three-dimensional space in $\R^5$ at each vertex. Projection to
the next vertex must perform a prescribed operation. A projection
to any vertex other than the current one or its successor must
satisfy a quantitative bound. We need this bound to handle
arbitrary holding times in Section~\ref{sec:five}.

\subsection{The action on symmetric matrices}

We use coordinates $(t,x)$ with $x\in\R^2$ for a real symmetric
matrix and write $\LL$ for the positive semidefinite cone. Set
\begin{equation}\label{eq:lor}
 X=\begin{pmatrix}t+x_1&x_2\\x_2&t-x_1\end{pmatrix},\qquad
 \LL=\{(t,x):t\ge\norm x\},\qquad m(X)=t-\norm x .
\end{equation}
Thus $t(X)$ is half the trace and $m(X)$ is the least eigenvalue.
As before, $u=(0,1)\tr$. Let $v=uu\tr$, so $t(v)=1/2$.
For $\det M>0$ set
\begin{equation}\label{eq:action}
      \HH(M)X=\frac{MXM\tr}{\det M}.
\end{equation}
This is a representation, unchanged by multiplying $M$ by a
nonzero scalar. It preserves $\LL$ and its interior. For
$\zeta=Mu/\sqrt{\det M}$ we have $\HH(M)v=\zeta\zeta\tr$. Thus for any row $f$,
\[
        f(\HH(M)v) f\tr=(f\zeta)^2=\frac{(fMu)^2}{\det M}.
\]
The linear functional $X\mapsto fXf\tr$ vanishes at $\HH(M)v$
exactly when $fMu=0$.

We need a sequence of operations that can implement any one planar
letter or omit it. For a unit vector $d\in\R^2$, $\theta>0$,
$c=\cosh\theta$ and $s=\sinh\theta$, write
\begin{equation}\label{eq:boost}
 H(d,\theta)=\begin{pmatrix}
                   c&s d\tr\\s d&I+(c-1)dd\tr
                \end{pmatrix}.
\end{equation}
The inverse of this Lorentz boost is $H(-d,\theta)$.
For example, the diagonal matrix $\diag(E,1)$ with $E>1$ acts
by the boost $H(e_1,\log E)$ under $\HH$.
Orthogonal conjugation on symmetric matrices acts orthogonally on
the two spatial coordinates. Diagonalization now shows that
$\HH(S)$ is a boost for every nonscalar positive definite symmetric
$S$. For rational $S$, $c$ and $s d$ are rational by
\eqref{eq:action}, even when $d$ is irrational.

\begin{lem}\label{lem:optional}
For a rational planar matrix $M$ with eigenvalues $1,D$ as in
Lemma~\ref{lem:planarinput}, a bounded number of boosts with rational
entries can implement either $I$ or $\HH(M)$. There is just one
edge with two choices, both along $e_1$.
\end{lem}

\begin{proof}
Choose a rational eigenbasis $B$ of positive determinant with
$M=B\diag(1,D)B^{-1}$. We explain how to implement $\HH(B)$ and
$\HH(B^{-1})$. Up to an overall sign, Gaussian elimination factors
a rational planar matrix of positive determinant into unit shears
and positive diagonal matrices. A row addition suffices to obtain a
nonzero first pivot. The number of factors is bounded independently
of the entries. For a shear $T$, the matrix $\diag(1,2)^{-1}T$ is
triangular with distinct positive rational eigenvalues. If it equals
$P\Lambda P^{-1}$ in a rational eigenbasis, then
\[
           P\Lambda P^{-1}=(P\Lambda P\tr)(PP\tr)^{-1}.
\]
Both factors are symmetric positive definite. Together with
$\diag(1,2)$ this implements the shear, omitting scalar factors.

We apply $\HH(B^{-1})$, then either $H(e_1,\log2)$ or
$H(e_1,\log(2/D))$, followed by $H(-e_1,\log2)$ and $\HH(B)$.
The two middle operations give $I$ or $\HH(\diag(1,D))$, as
required.
\end{proof}

\subsection{A circuit with a prescribed gain}

We concatenate the sequences of Lemma~\ref{lem:optional} in a
fixed order, one for each planar matrix. The resulting block can
implement any subsequence, including the empty one. Since a nonzero
squared evaluation can be very small, we also need a large scalar
gain. We construct the gain together with the changes of coordinates
needed to realize it by projections.

At vertex $i$ we store the spatial variable $x$ as $A_i x$ with
$A_i$ a positive rational diagonal matrix. Here $A_i$ denotes a
coordinate change local to this construction. On an edge $j\to i$
whose desired operation is $aH(d,\theta)$ we arrange
\begin{equation}\label{eq:frame}
  A_i^{-1}A_j=aI+(\mu-a)dd\tr,\qquad
               ae^{-\theta}<\mu<ae^\theta .
\end{equation}
For the blocks already constructed $A_i=A_j=I$, $a=\mu=1$.

Append four edges to the block. Choose an integer $G>1$ and
a common rational $e^\theta>G^2$. The operations in chronological
order are specified by
\begin{equation}\label{eq:amplify}
 \begin{array}{c|cccc}
   &1&2&3&4\\ \hline
   a&G&G&1&1\\
   d&e_1&e_2&-e_2&-e_1\\
   \mu&1/G&1/G&1&1\\
   A_{\rm destination}&\diag(G,1/G)&I&I&I
 \end{array}
\end{equation}
The conditions in \eqref{eq:frame} hold on all four edges. The
last two boosts undo the first two, leaving $G^2 I$.
We use two copies of the augmented block in a circuit of $N$ edges
based at the root, vertex $0$. Opposite edges then have the same
set of available operations. This symmetry will let us close the
polygon construction. At each visit to an optional edge the choice
is independent of all others, including that on the opposite edge.
There is a unique last edge into the root. A full circuit acts by
\begin{equation}\label{eq:circuit}
                    G^4\HH(M_w),\qquad |w|\le M_0 ,
\end{equation}
where $M_0$ is twice the planar list length. We can perform any
planar word, one letter per circuit, by selecting just that letter
in the first half and none in the second.

For each $M_w$ in \eqref{eq:circuit}, the map $\HH(M_w)$ multiplies
both $t$ and $m$ on $\LL$ by at least
$\sigma_{\min}(M_w)^2/\det M_w$, where $\sigma_{\min}$ denotes
the least singular value. For $t$ this follows by taking the trace
in \eqref{eq:action} and using $M_w\tr M_w\succeq\sigma_{\min}(M_w)^2I$.
For $m$ use $X\succeq m(X)I$. There are only finitely many choices
in one circuit, so we can choose $G$ such that, for
$Y=G^4\HH(M_w)X$ and $X\in\LL$,
\[
                      t(Y)\ge2t(X),\qquad m(Y)\ge2m(X).
\]
Only for Lemma~\ref{lem:planarinput}(1) do we impose the additional
condition
\begin{equation}\label{eq:G}
                       G^4\ge4 B^{2M_0}
\end{equation}
using the constant in \eqref{eq:height}, since each planar
determinant is $D<1$. All these choices are effective.

\subsection{The two extra coordinates}

For a projection at a given vertex, the polygon lets us distinguish
that vertex and its predecessor from all other sources. Choose a
centrally symmetric convex $N$-gon with rational vertices
$p_i$ in cyclic order, no three collinear. For example, take
$N/2$ distinct rational points on an open semicircle and their
negatives. Indices are read modulo $N$. For $j=i-1$ write
$w_i=p_j-p_i$ and choose a rational inward normal $b_i$ to the
edge, with opposite normals at opposite edges. For $k\ne i,j$,
\begin{equation}\label{eq:normal}
    p_k-p_i=\alpha_{ik}w_i+\beta_{ik}b_i,\qquad \beta_{ik}>0 .
\end{equation}
The component along $b_i$ vanishes precisely at the two allowed sources.
Figure~\ref{fig:polygon} shows how the stored matrix should change
for each source. We seek embeddings $U_k$ and readout maps $V_i$
such that $V_i U_k$ acts as indicated for $k=i,j$. For a jump from
any other $k$ we require the indicated lower bound, with $L>0$ as
large as we please.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.88cm,y=0.8cm,font=\small,>=stealth]
\definecolor{indigoB}{RGB}{0,102,184}
\definecolor{vermB}{RGB}{191,66,0}
\draw[thick,gray] (-1,1)--(0,0)--(2,0)--(3,1)--(3,3)--(2,4)--(0,4)--(-1,3)--cycle;
\foreach \x/\y in {-1/1,0/0,2/0,3/1,3/3,2/4,0/4,-1/3}
  \fill (\x,\y) circle[radius=1.5pt];
\draw[indigoB,->,very thick] (2,0)--(0,0) node[midway,below] {$w_i$};
\draw[indigoB,->,very thick] (2,0)--(2,1) node[above] {$b_i$};
\draw[vermB,->,thick] (2,0)--(0,4);
\draw[vermB,thick,dashed] (0,0)--(0,4) node[midway,left] {$4b_i$};
\node[below left] at (0,0) {$p_j$};
\node[below right] at (2,0) {$p_i$};
\node[above] at (0,4) {$p_k$};
\node[anchor=west] at (4,3.78) {Source};
\node[anchor=west] at (6.25,3.78) {Target action on $X\in\LL$};
\node[anchor=west,font=\footnotesize] at (4,0) {Construction~\ref{con:projection} and Lemma~\ref{lem:jump}};
\node[anchor=west] at (4,2.8) {$i$};
\node[anchor=west] at (6.25,2.8) {$V_i U_i=I$};
\node[anchor=west,text=indigoB] at (4,1.85) {$j=i-1$};
\node[anchor=west,text=indigoB] at (6.25,1.85) {$V_i U_j=aH(d,\theta)$};
\node[anchor=west,text=vermB] at (4,.9) {$k\ne i,j$};
\node[anchor=west,text=vermB] at (6.25,.9) {$m(V_i U_k X)\ge L\,t(X)$};
\end{tikzpicture}
\caption{The arrow from destination $p_i$ to source $p_k$ represents
$p_k-p_i=w_i+4b_i$.}
\label{fig:polygon}
\end{figure}

On the forward edge, the two coordinates that record the polygon
position must also encode a linear function of the spatial variable
$x$. We use a small displacement in the normal direction.

\begin{construction}\label{con:projection}
Choose a rational column $h_i$ with $h_i\tr A_j=\gamma d\tr$
for some $\gamma>0$. Use $h_i=d$ on the axes of
\eqref{eq:amplify} and on every optional edge, where both operations
have the same direction. On all other edges take $h_i=s d$ with
$s$ as in \eqref{eq:boost}, or $h_i=d$ when $d$ is a signed
coordinate vector. Impose $h_{i+N/2}=h_i$.
For rational $\varepsilon>0$ let $D_0=0$ and set
\begin{equation}\label{eq:offset}
                     D_j-D_i=\varepsilon b_i h_i\tr .
\end{equation}
The differences sum to zero since $b_{i+N/2}=-b_i$ and the
corresponding columns $h_i$ agree.
For each operation at $i$ define $C_i:\R^2\to\R^3$ on the
basis $w_i,b_i$ by
\begin{equation}\label{eq:read}
     C_i w_i=\binom{ac-1}{as d},\qquad
     \varepsilon C_i b_i=\frac1\gamma\binom{as}{(ac-\mu)d}.
\end{equation}
Use ambient coordinates $(t,p,Y)\in\R\times\R^2\times\R^2$ and put
\begin{equation}\label{eq:maps}
 \begin{split}
      U_i(t,x)&=(t,p_i t+D_i A_i x,A_i x),\\
      V_i(t,p,Y)&=(t,A_i^{-1}Y)+C_i(p-p_i t-D_iY),\\
      P_i&=U_i V_i .
 \end{split}
\end{equation}
Let $\PP$ be the list of all $P_i$, one for each available
operation on each edge. The two operations on an optional edge
share $U_i$ but have their own $V_i$ and $P_i$.
\end{construction}

All matrices are rational. In particular, when $h_i=s d$ we have
$a=\mu=1$ and $\gamma=s$. By \eqref{eq:read},
$\varepsilon C_i b_i=(1,(s d)/(c+1))$ in block notation.
For a signed coordinate vector with $h_i=d$, $\gamma$ is the
corresponding entry of $A_j$. Also $V_iU_i=I$, so
$P_i$ is a projection of rank three. The inequalities in
\eqref{eq:frame} mean $as>|ac-\mu|$, which is exactly the condition
$\varepsilon C_i b_i\in\operatorname{int}\LL$.

\begin{lem}\label{lem:jump}
On the preceding vertex $j=i-1$ we have $V_i U_j=aH(d,\theta)$.
For every $L>0$ we can choose $\varepsilon$ so that on every other
source $k\ne i,j$,
\begin{equation}\label{eq:jump}
               m(V_i U_k X)\ge L\, t(X)\qquad(X\in\LL).
\end{equation}
The cone $K=\sum_i U_i\LL$ is a proper cone in $\R^5$, and
$V_iK\subseteq\LL$ for every choice.
\end{lem}

\begin{proof}
For the preceding vertex we compute from \eqref{eq:offset}
\[
 V_i U_j(t,x)=(t,A_i^{-1}A_jx)
            +t C_i w_i+\varepsilon C_i b_i\,\gamma d\tr x .
\]
Substituting \eqref{eq:frame} and \eqref{eq:read} gives top coordinate
$a(ct+s d\tr x)$ and spatial part
$a(x+sdt+(c-1)dd\tr x)$.

For $k\ne i,j$ normalize $t=1$. The base of $\LL$ is compact.
In $V_iU_k$ the term from \eqref{eq:normal} along the normal is
$(\beta_{ik}/\varepsilon)(\varepsilon C_i b_i)$. Its least
eigenvalue tends to positive infinity. The remaining terms are
bounded, since $C_i w_i$ is fixed, $D_k-D_i=O(\varepsilon)$ and
$C_i=O(1/\varepsilon)$. Superadditivity of the least eigenvalue
gives \eqref{eq:jump} simultaneously for finitely many choices.
For a rational bound $L$ a sufficiently small rational
$\varepsilon$ can be found, for example, by testing the inequalities
on the unit disk by real quantifier elimination.

All $V_iU_k$ preserve $\LL$. The section of $K$ at $t=1$ is the
convex hull of finitely many compact disks. The cone is closed and
pointed. The vectors $(1,p_i,0)$ span the first three coordinates
and $U_0$ supplies the other two, so $K$ has interior. We obtain
$V_iK\subseteq\LL$, hence also $P_i K\subseteq K$.
\end{proof}

\subsection{Bounds for paths of arbitrary length}

A product of the $P_i$ between $U_0$ and $V_0$ describes a path
from the root back to the root. We count the final $V_0$ as an
arrival. A stay acts by $I$ even if the choice at the vertex changes.
After deleting stays, we call a move to the next vertex a forward
move and any other move a \emph{jump}. A path from the root back to
the root without jumps consists of full circuits. For the exponent
gap we also need a starting point just before the root. We use
\begin{equation}\label{eq:pre}
        z=U_0v,\qquad a_*=U_{N-1}(V_0U_{N-1})^{-1}v.
\end{equation}
On the last edge Lemma~\ref{lem:jump} gives $V_0U_{N-1}=aH(d,\theta)$.
Its inverse $a^{-1}H(-d,\theta)$ preserves $\LL$ by \eqref{eq:boost}.
Thus $P_0a_*=z$ and the stored state at $N-1$ has strictly positive
$t$, independent of $\varepsilon$.

The next bound is uniform in both the number of jumps and the
length of the path after the last jump.

\begin{lem}\label{lem:paths}
The choices in Lemma~\ref{lem:jump} can ensure
$m(V_0 Z z)\ge4$ and $m(V_0 Z a_*)\ge4$ whenever the respective
path of the projection product $Z$ contains a jump. With no jump,
either path gives $G^{4r}\HH(M_w)v$ for some $r\ge0$,
$|w|\le M_0 r$.
\end{lem}

\begin{proof}
On a forward edge let $Y=aH(d,\theta)X$. By \eqref{eq:boost},
$t(Y)\ge a(c-s)t(X)=ae^{-\theta}t(X)$. Since $X\succeq m(X)I$
and $H(d,\theta)$ preserves $\LL$, we also have
$m(Y)\ge a m(X)m(H(d,\theta)I)=ae^{-\theta}m(X)$.
Each complete circuit at the root at least doubles both quantities
by the choice of $G$ following \eqref{eq:circuit}. A forward segment
has at most two incomplete circuits, each using any given edge
at most once. Since $e^{-\theta}\ge1/(2c)$, a common lower factor
for both quantities on every forward segment is
\[
     \kappa=\left(\prod_{i=0}^{N-1}
           \min_{\text{choices at }i}\min\{1,a/(2c)\}
           \right)^2>0 .
\]

Let $t_0>0$ be the smaller of the two initial values of $t$ in
\eqref{eq:pre}. Choose $L$ with $L\kappa\ge1$ and
$L\kappa^2 t_0\ge4$. Before the first jump we have $t\ge\kappa t_0$,
so after it $m\ge L\kappa t_0$. Each subsequent forward segment
and jump together give a factor at least $L\kappa$ on $m$, since
$t\ge m$. Thus the last segment leaves $m\ge L\kappa^2t_0\ge4$.
With no jump a path starting at $N-1$ first goes to the root
with stored state $v$, possibly on the final readout. The rest
follows from \eqref{eq:circuit}.
\end{proof}

\section{Undecidability for continuous flows}\label{sec:five}

We use linear functionals on the stored symmetric matrix $X$.
On $X=\zeta\zeta\tr$ the first test gives a scalar square whose zero set
varies with the input. The second gives a quadratic form in $\zeta$
that is negative on a small interval of lines. Both tests must
cover all finite holding times. Since each $P\in\PP$ is idempotent,
\begin{equation}\label{eq:hold}
                 e^{t(P-I)}=e^{-t}I+(1-e^{-t})P .
\end{equation}
A product of holds with generators $P-I$ is therefore a convex
combination of words $Z$ in $\PP$, one for each choice of factors
to omit. Lemma~\ref{lem:paths} applies to $V_0 Z z$ and $V_0 Z a_*$
for each such $Z$. We treat the return generator separately by
Lemma~\ref{lem:return}.

We use the first test in dimension five and the second in dimension
six for Theorem~\ref{th:C}. The second test also underlies the
separate construction for the exponent gap in Theorem~\ref{th:gap}.

\subsection{Five dimensions with only the return varying}

For the fixed list of Lemma~\ref{lem:planarinput}(1) take the
projections of Section~\ref{sec:polygon}, with \eqref{eq:G}.
Put
\begin{equation}\label{eq:y}
     l_n X=f_n X f_n\tr,\qquad y_n=l_n V_0,\qquad R_n=z y_n .
\end{equation}
Since $l_n v=1$, we have $R_n^2=R_n$. Thus \eqref{eq:hold} also
applies to this rank-one return projection. Moreover,
$l_n X\ge m(X)$ on $\LL$ because $\norm{f_n}\ge1$. Hence
$R_n K\subseteq K$ by Lemma~\ref{lem:jump}. We need bounds both
for individual words in the polygon projections and for powers of
a fixed average. The latter bound must hold even when an individual
word gives zero.

\begin{lem}\label{lem:square}
For every projection word $Z$ in $\PP$, $y_n Z z$ is zero or at
least one. A zero exists exactly when $f_nM_wu=0$ for some planar
word. For every convex combination $\bar P$ of $\PP$ and every
integer $k\ge0$,
\begin{equation}\label{eq:reversal}
                       y_n\bar P^k z\ge1
\end{equation}
on every input.
\end{lem}

\begin{proof}
A jump gives a value at least four by Lemma~\ref{lem:paths}. In
the absence of a jump, $r$ complete circuits give the value
\[
                    G^{4r}\frac{(f_n M_w u)^2}{\det M_w}.
\]
For $r=0$ this equals one. If $r\ge1$ and $w$ is empty, then
$M_w=I$ and $f_nu=1$, so the value is $G^{4r}\ge4^r$.
For a nonempty $w$ with $f_n M_wu\ne0$, the value is at least
$G^{4r}B^{-2|w|}\ge4^r$ by \eqref{eq:height}, $|w|\le M_0r$,
$\det M_w=D^{|w|}$ and \eqref{eq:G}.
Taking one planar letter on each circuit realizes every desired
word. This proves the equivalence.

In the expansion of $\bar P^k$, a word and its reversal have the
same weight. The path of the reversed word between $U_0$ and $V_0$
has the opposite sequence of vertices, with the same two endpoints.
Any zero requires at least one entire forward circuit with no jumps.
Its reversal contains a jump since $N>2$, so the two evaluations
sum to at least four. If neither is zero, each is at least one.
Averaging proves \eqref{eq:reversal}.
\end{proof}

The exponential series now explains why a constant mixture can
fail even when an ordered product succeeds.

\begin{proof}[Proof of the five-dimensional reduction in Theorem~\ref{th:C}]
Take generators $P-I$, $P\in\PP$, and $R_n-I$. If $y_n Z z=0$,
then $\rho(R_n Z)=0$. Replace all projections in this product by
sufficiently long finite holds as in \eqref{eq:hold}. The resulting
spectral radius is strictly below one by continuity. All durations
can be arbitrarily large multiples of any specified sampling step.

In the absence of a zero, \eqref{eq:hold} and Lemma~\ref{lem:square}
give $y_n X z\ge1$ for every finite word before adding the return.
Lemma~\ref{lem:return} gives the bound for all endpoints in the hull.
In particular the state $z$ cannot decay. Since a single projection
generator has exponent zero, $\lambda=0$ in each of the timing
classes on these inputs.

Every constant mixture is $(1-p)(\bar P-I)+p(R_n-I)$ with
$0\le p\le1$ and $\bar P=\sum_{P\in\PP} q_P P$ a convex combination
of the polygon projections. By \eqref{eq:reversal},
\[
   y_n e^{t(\bar P-I)} z
      = e^{-t}\sum_{k\ge0}\frac{t^k}{k!}\,y_n\bar P^k z\ge1 .
\]
The average $\sum_{P\in\PP}q_P y_n e^{t(P-I)}z$ would involve only
powers of individual projections. For the flow of $\bar P-I$ we
need the mixed products in $\bar P^k$. Applying Lemma~\ref{lem:return}
to this single generator $\bar P-I$ and the return excludes a
Hurwitz mixture even if a zero exists.

The cone $K$ is invariant by \eqref{eq:hold} and \eqref{eq:y}.
Only $R_n$ varies. Its image is the fixed line of $z$, and its
entries have degree at most two in the bounded rational $\xi_n$.
All constants and the number of modes are independent of $n$.
This gives the five-dimensional hardness result by
Lemma~\ref{lem:planarinput}(1), with membership by
Corollary~\ref{cor:search}.
\end{proof}

\subsection{A strict sign and the effect of a jump}

To obtain strictly Metzler generators by Construction~\ref{con:lift},
we need a functional that vanishes at $v$ and takes a negative value
on a successful word. For the exponent gap we need a functional
with initial value one. We use Lemma~\ref{lem:planarinput}(2) and
define two functionals on symmetric matrices by
\begin{equation}\label{eq:sign}
       p_\delta^j X=X_{11}-2\delta X_{12}
                         +j\,\tfrac34\delta^2 X_{22},
              \qquad j=0,1 .
\end{equation}
Both quadratic forms $\zeta\mapsto p_\delta^j(\zeta\zeta\tr)$
are negative at $\zeta=(\delta,1)\tr$ and positive at $e_1$.
After a jump, even a large least eigenvalue of $X$ does not
determine the signs of $p_\delta^j X$. The mixed entry $X_{12}$
could grow faster still. We therefore bound $|X_{12}|/X_{11}$
through all subsequent circuits.

\begin{lem}\label{lem:sign}
For each input one can effectively choose the polygon parameters
and a rational $0<\delta\le1/2$ such that the rows
\[
            g_0=p_\delta^0 V_0,\qquad
            g_1=\frac{4}{3\delta^2}p_\delta^1 V_0
\]
satisfy $g_0z=0$ and $g_1a_*=g_1z=1$. If the machine never accepts
the input, every projection word $Z$ in $\PP$ satisfies
\begin{equation}\label{eq:reject}
                  g_0 Z z\ge0,\qquad g_1 Z a_*\ge1 .
\end{equation}
If the machine accepts, some word $Z$ gives both negative
evaluations from $z$, namely $g_0Zz<0$ and $g_1Zz<0$.
For every input and every convex average $\bar P$ of $\PP$ we have
\begin{equation}\label{eq:mean}
                            g_0\bar P^k z\ge0\qquad(k\ge0).
\end{equation}
The number of projections is bounded independently of the input.
\end{lem}

\begin{proof}
We first arrange uniform bounds near $\delta=0$. We then control
the ratio of entries after the last jump, independently of the
number of subsequent circuits. Finally we examine paths without
jumps and powers of averages.

\textbf{Step 1. Choices before fixing $\delta$.}
For fixed machine input the only varying matrix is that of
\eqref{eq:release}. It is upper triangular with diagonal $1,D$,
and its upper entry is nonzero at $\delta=0$. An eigenbasis of
determinant one is an upper unit shear with off-diagonal entry
given by the upper entry divided by $D-1$. Thus it and its inverse
vary continuously near zero. In the factorization in
Lemma~\ref{lem:optional}, the eigenbasis of
$\diag(1,2)^{-1}T$ for either shear may itself be taken upper
unit triangular with nonzero off-diagonal entry. Both symmetric
factors then have nonzero off-diagonal entries. In particular
neither becomes scalar. On these edges $h_i=s d$ and the formulas
in \eqref{eq:read} use $c,s d$ continuously. Consequently we
may fix the number of edges and use continuous data near zero,
rational for rational $\delta$. The number of edges is uniformly
bounded by the fixed list size and the bounded factorizations in
Lemma~\ref{lem:optional}.

At $\delta=0$ choose $G$ so that the lower factors for $t$ and
$m$ following \eqref{eq:circuit} are both strictly greater than
two. Take a slightly smaller $\kappa$ than in the proof of
Lemma~\ref{lem:paths} and a common strict upper bound $\Lambda>1$
for the increase factor of $t$ on a forward edge, using $ae^\theta$.
Choose $L>16\Lambda$, large enough for the bounds of
Lemma~\ref{lem:paths} with slack. Then choose $\varepsilon$ small
enough for \eqref{eq:jump} with slack on $t=1$.
These choices hold throughout a neighborhood of zero by continuity.

After the last jump, let $Y$ denote the stored matrix at the first
subsequent arrival at the root, including arrival by the jump itself.
There is a uniform $K_0\ge1$ such that
\begin{equation}\label{eq:cond}
                       \norm Y\le K_0 m(Y).
\end{equation}
Indeed, normalize the input to the jump by $t=1$. It lies on
a compact base, the jump has a strict lower bound on $m$, and
the remaining forward segment has length less than $N$ after
stays are removed. Thus the least eigenvalue is bounded below and
the norm above, uniformly over the finite choices and a sufficiently
small closed interval of $\delta$.

\textbf{Step 2. All later circuits.}
The final matrix is $X=c' B Y B\tr$ for $c'>0$, with $B$ a
product of planar letters or the identity. Since $B$ preserves
$E_R$, testing $(1,0)\tr$ and $(1,\pm1/R)\tr$ gives
\[
        |B_{21}|\le B_{11}/R,\qquad
        R|B_{21}\pm B_{22}/R|\le B_{11}\pm B_{12}/R .
\]
Adding the last two inequalities gives $|B_{22}|\le B_{11}$,
so the rows satisfy $\norm{r_2}\le2\norm{r_1}$. We deduce from
\eqref{eq:cond} that
\[
  |X_{12}|\le c'\norm Y\norm{r_1}\norm{r_2}
                   \le2K_0 X_{11}.
\]
Choose $8\delta K_0\le1$. Then $p_\delta^j X\ge X_{11}/2\ge
m(X)/2$ for both rows. Lemma~\ref{lem:paths} now gives the
required bounds for paths with jumps. The choices are effective.
One may search over rational bounds, a rational neighborhood and
rational $\delta$, checking the finitely many edge and circuit
bounds and \eqref{eq:cond} on the normalized base by real algebraic
decision. The continuity argument ensures termination.

\textbf{Step 3. The paths without jumps.}
Starting with $z$ at the root or arriving there from $a_*$, we
have stored state $v$ before the first circuit. By
Lemma~\ref{lem:paths} the final matrix is $X=\zeta\zeta\tr$ for a column
$\zeta=(x,y)\tr$. By the choice of $G$ in Step~1, after $r$ complete
circuits we have $x^2+y^2=2t(X)\ge 2^{r+1}t(v)=2^r\ge1$.

If the machine never accepts, Lemma~\ref{lem:planarinput}(2)
gives either $x=0$ or $|x|\ge2|y|$. In the first case
$p_\delta^0 X=0$ and $4p_\delta^1 X/(3\delta^2)=y^2\ge1$.
In the second, $x^2\ge4/5$ and $x^2-2\delta xy\ge x^2/2$.
Thus $p_\delta^0 X\ge0$ and $4p_\delta^1 X/(3\delta^2)\ge1$
since $\delta\le1/2$. Applied to $V_0Zz$ and $V_0Za_*$
respectively these bounds give \eqref{eq:reject}.

If the machine accepts, we realize a successful word by complete
circuits starting from $z$. Then $x=\delta y\ne0$ and both
functionals in \eqref{eq:sign} are negative on $X=V_0Zz$.

\textbf{Step 4. Reversal.}
A negative $g_0 Z z$ can occur only on a path without jumps, with
$d\ge N$ nonstationary edges including the final readout if it
changes vertex. Its absolute value is bounded by
$4t(X)\le2\Lambda^d$. In the reverse path all $d$ moves are jumps,
including the connections to the root. Starting with $t(v)=1/2$
gives $m\ge L^d/2$ at the end, so by Step~2 the reversed evaluation
is at least $L^d/4$. It dominates the absolute value of the
negative evaluation. Equal weights for reversed words prove
\eqref{eq:mean}.
\end{proof}

\subsection{Strictly Metzler generators in dimension six}

Since $g_0z=0$ in Lemma~\ref{lem:sign}, we can apply
Construction~\ref{con:lift} to the polygon projections.
The resulting six-dimensional generators are strictly Metzler
in physical coordinates. Here all eigenvalues are integers,
whereas the commuting construction in Theorem~\ref{th:B}
used rotations.

\begin{proof}[Proof of the six-dimensional reduction in Theorem~\ref{th:C}]
Index the entries $P_i$ of $\PP$ separately, including both
choices at each optional edge. In \eqref{eq:lift} take $L_i=P_i$,
$v=z$ and $\ell=g_0$. Choose a sufficiently large integer $a>1$
and then a sufficiently small rational $\eta>0$. In auxiliary coordinates we have
$D_i=0\oplus(P_i-aI)$ and $C=uf-I$. Both are diagonalizable,
with spectra $\{0,1-a,-a\}$ and $\{0,-1\}$, respectively.
We compute gains in these coordinates for the physical list
$SD_iS^{-1},SCS^{-1}$. For each projection,
\begin{equation}\label{eq:expP}
                    e^{tP_i}=I+(e^t-1)P_i .
\end{equation}
For a word $X$ in the $D_i$ let $\widetilde Z$ be the product of
the corresponding $e^{tP_i}$ with the same times in the same order.
Expanding by \eqref{eq:expP}, we obtain a nonnegative linear
combination of projection words $Z$. If the machine never accepts,
each such word satisfies $g_0Zz\ge0$ by \eqref{eq:reject}.
Thus $fXu\ge1$ by \eqref{eq:gain}, excluding stabilization by
Lemma~\ref{lem:return}. The return alone gives $\lambda=0$.

If the machine accepts, choose a word $Z$ with $g_0 Z z<0$.
For this sequence of projections, $e^{-T}\widetilde Z\to Z$
as all the hold times tend to infinity, where $T$ is their sum.
Thus $g_0\widetilde Z z<0$ for all sufficiently long holds.
By \eqref{eq:gain} and positivity in physical coordinates,
$0<fXu<1$. We can append a long return directly to $X$.
The holds of the $D_i$ and the return can all have durations
that are large multiples of any given grid step.

Finally, for $\bar P=\sum_i q_i P_i$ a convex combination,
\eqref{eq:mean} gives $g_0 e^{t\bar P}z\ge0$ by the exponential
series. Thus the single generator
$\bar D=\sum_i q_iD_i=0\oplus(\bar P-aI)$ satisfies
$fe^{t\bar D}u\ge1$ by \eqref{eq:gain}. Applying
Lemma~\ref{lem:return} to $\bar D$ and $C$ excludes every
Hurwitz mixture of the physical generators. Repetitions give a common list
length from the fixed bound on the number of modes. This proves
hardness in dimension six. Corollary~\ref{cor:search} gives
membership in $\ce$. The Lie algebra assertion in both dimensions
remains for Proposition~\ref{prop:lie}.
\end{proof}

\subsection{A fixed exponent gap in dimension five}

In the preceding reductions the contraction per unit time can be
very small. To obtain a fixed gap we use $g_1$ from
Lemma~\ref{lem:sign} and seek a matrix coefficient that vanishes at
an actual finite endpoint. A successful word gives a negative value
from $z$. We start at $a_*$, just before the root. By varying the
duration of the first hold at the root, we can then interpolate
between two signs of the final evaluation.

\begin{thm}\label{th:gap}
For a fixed number of rational generators of order five it is
undecidable under the promise whether $\lambda\le-1$ or
$\lambda=1$. The same reduction applies to listed and convexified
controls in free time and with any fixed positive minimum dwell.
It also applies to convexified holds on any fixed grid with any
fixed minimum number of steps. The generators are diagonalizable
with integral spectra.
\end{thm}

\begin{proof}
Before a scalar shift take $P-I$ for $P\in\PP$ of
Lemma~\ref{lem:sign} and $4(R-I)$ for $R=a_* g_1$.
If the machine never accepts, \eqref{eq:reject}, \eqref{eq:hold}
and Lemma~\ref{lem:return} exclude stabilization. The return alone
gives exponent zero. If the machine accepts, fix circuits realizing
a successful planar product $B$. We will obtain a finite endpoint
$X$ with $g_1Xa_*=0$.

\textbf{Step 1. Two evaluations of different magnitudes.}
Form a projection product $Z_k$ by one full circuit selecting no
letters, then $k$ circuits selecting only $\diag(1,D)$ once
each, then the fixed successful circuits. Start with the projection
at vertex $1$ and include the root projection at each circuit end.
We claim
\begin{equation}\label{eq:ratio}
              g_1 Z_k z<0,\qquad
              \frac{g_1 Z_k a_*}{|g_1 Z_k z|}\longrightarrow+\infty .
\end{equation}
The first circuit gives $G^4v$ from $z$ and a positive definite
matrix $Y$ from $a_*$ since the first move from $N-1$ to $1$
is a jump. After removing the common gains of the next $k$ circuits,
the diagonal actions multiply $v$ by $D^k$ and send $Y$ to
\[
             \begin{pmatrix}D^{-k}Y_{11}&Y_{12}\\
                              Y_{12}&D^kY_{22}\end{pmatrix}.
\]
We can also omit the common scalar gain of the fixed successful
circuits. After $\HH(B)$ the coefficient of $D^{-k}$ under $p_\delta^1$ is
\[
       \frac{Y_{11}}{\det B}\,
       p_\delta^1\big((Be_1)(Be_1)\tr\big)>0 .
\]
Indeed $Y_{11}>0$, $\det B>0$ and $Be_1=(x,y)\tr$ lies in
$E_R\setminus\{0\}$. Thus $x\ge R|y|$ and
$x^2-2\delta xy\ge x^2/2>0$. The evaluation from $z$ is a negative
constant times $D^k$ by the success of $B$. This proves
\eqref{eq:ratio}.

\textbf{Step 2. A zero with finite holds.}
Place a root hold of length $t$ first. Since $P_0a_*=z$, the
evaluation with the subsequent projections is
\[
           e^{-t}g_1 Z_k a_*+(1-e^{-t})g_1 Z_k z .
\]
At any prescribed admissible $t_0>0$ it is positive for large $k$,
and for that $k$ it is negative at some $t_1>t_0$.
Replacing the subsequent projections by sufficiently long finite
holds preserves both strict signs. Continuity in $t$ gives a zero
in $[t_0,t_1]$ for free time or minimum dwell.

On a convexified grid, sufficiently long admissible holds for the
root and the successful circuits give a negative evaluation since
$P_0a_*=z$. Keeping the durations fixed, interpolate each generator
linearly to $4(R-I)$ using the same parameter. At the other end
every hold fixes $a_*$, so the evaluation is $g_1a_*=1$.
The intermediate zero therefore occurs at an admissible grid
endpoint $X$ whose holds include a return component.

\textbf{Step 3. The shift.}
In each of these timing classes we may append arbitrarily long
admissible returns to $X$ and repeat the resulting period. Thus
for an accepted input the last assertion of Lemma~\ref{lem:return}
with $b=4$ gives $\lambda\le-2$. Adding $I$ to all generators
raises both exponents by one. The spectral assertion follows from
idempotence.
\end{proof}

On a grid we interpolate continuously within the convex hull.
The argument gives no fixed-gap conclusion for an arbitrary grid
when only listed modes are allowed. Theorem~\ref{th:gap} imposes
no requirement that only one mode vary or that the flows preserve
a prescribed cone.

\subsection{Irreducibility of the constructions}

Although the computation takes place in three-dimensional
subspaces, the generators have no common nonzero proper invariant
subspace. We prove the remaining assertion of Theorem~\ref{th:C}
and the same assertion for Theorem~\ref{th:gap}. The real Lie
algebra generated by a list is the linear span of its elements and
their iterated commutators. For matrices of order $d$ write
$A^0=A-(\trace A)I/d$.

\begin{prop}\label{prop:lie}
In both constructions of Theorem~\ref{th:C} and in
Theorem~\ref{th:gap}, the matrices $A^0$ generate
$\mathfrak{sl}_d(\R)$ as a Lie algebra.
\end{prop}

\begin{proof}
We first prove two spanning statements for the projections, then
use the rank-one return to analyze the Lie algebra.

\textbf{Step 1. Spanning at the root.}
Use the planar letter $M_-$ in Lemma~\ref{lem:planarinput}.
In its eigenbasis $(1,0)\tr,(-2,1)\tr$ the planar column
$u=(0,1)\tr$ has coordinates $(2,1)\tr$. Thus $v=uu\tr$ has
three nonzero coordinates in the induced basis of symmetric matrices.
The same holds for the coefficients of the quadratic forms
defining the rows $l_n$ and $p_\delta^j$. Indeed,
under $x=X-2Y,\ y=Y$ these forms become
\[
    (-\xi_n X+(1+2\xi_n)Y)^2,\qquad
    (X-2Y)^2-2\delta(X-2Y)Y+j(3\delta^2/4)Y^2 .
\]
Here $\xi_n>0$ and $\delta>0$. The three eigenvalues of
$\HH(M_-)$ are $D^{-1},1,D$. By the Vandermonde determinant,
the three columns $\HH(M_-)^k v$, $k=0,1,2$, span the symmetric
matrices. For each $h\in\{l_n,p_\delta^0,p_\delta^1\}$ the three
rows $h\HH(M_-)^k$ span the dual. Each power is available up to
a nonzero factor on full circuits.

\textbf{Step 2. Spanning in the ambient space.}
In each construction let $Z$ range over products in its own list
$\PP$. From $z=U_0v$ in
\eqref{eq:pre} we can follow the root circuits by forward edges
to $i$. Their action in the stored coordinates is invertible.
Hence the span of the columns $Zz$ contains every $\im U_i$,
so it is $\R^5$ by Lemma~\ref{lem:jump}. The columns $Za_*$
also span $\R^5$ since $P_0a_*=z$.

For the row products $fZ$, take $f=y_n=l_nV_0$ in
\eqref{eq:y} or $f=g_j$ in Lemma~\ref{lem:sign}. In the latter
case $f$ is a nonzero multiple of $p_\delta^j V_0$.
We start with $P_i=U_iV_i$, follow forward edges to the root and
then perform root circuits. By Step~1 and invertibility along the
forward edges, the span of $fZ$ contains all rows of each $V_i$.

To check that their common kernel is zero, take $(t,p,Y)$
annihilated by every $V_i$. The spatial component of $C_i$ has
image in the line of $d$. On the last two edges of
\eqref{eq:amplify} the target frames are $I$ and the two directions
independent, so $Y=0$. At an optional edge write
$p-p_i t=\alpha w_i+\varepsilon\beta b_i$. For both choices
\eqref{eq:read} gives
\[
          (c-1)\alpha+s\beta=-t,\qquad
          s\alpha+(c-1)\beta=0.
\]
Hence $\alpha=t/2$ and $\beta=-ts/(2(c-1))$. The ratios
$s/(c-1)$ differ, so $t=0$ and $p=0$. This proves the row
spanning assertion.

\textbf{Step 3. The return and the Lie algebra.}
Write $W$ for a product of flows of the generators other than the
return, before any scalar shift. In dimension five the return
column and row are $(u,f)=(z,y_n)$ or $(a_*,g_1)$. Each polygon
projection is a limit of holds by \eqref{eq:hold}. Since the spans
of $Wu$ and $fW$ are closed, Step~2 gives the full space and its
dual, respectively.

In dimension six, \eqref{eq:lift} gives
$u=\binom{1}{\eta z}$ and $f=(1,\eta g_0)$ in auxiliary coordinates.
Here $W$ is a product of holds of $D_i=0\oplus(P_i-aI)$.
Since $a>1$, each such hold tends to $1\oplus0$ as its duration
tends to infinity. Thus the spans of $Wu$ and $fW$ contain $e_1$
and $e_1\tr$, respectively. For total duration $T=\sum_{j=1}^r t_j$, put
$\mathbf t=(t_1,\ldots,t_r)$ and $Z(\mathbf t)=e^{t_rP_{i_r}}\cdots e^{t_1P_{i_1}}$. Then
\[
    Wu-e_1=0\oplus\eta e^{-aT}Z(\mathbf t)z,\qquad
    fW-e_1\tr=0\oplus\eta e^{-aT}g_0Z(\mathbf t) .
\]
Dividing by $\eta e^{-aT}$ and multiplying by $e^{-T}$ leaves
the product $e^{-T}Z(\mathbf t)$ acting on $z$ and $g_0$. By
\eqref{eq:expP} this product tends to $P_{i_r}\cdots P_{i_1}$
as all durations tend to infinity. Thus the two spans contain
the five-dimensional spaces of Step~2 in the last five coordinates.
Similarity preserves these conclusions.

In either dimension write the return projection as $R=uf$.
If $x\ne0$ belongs to a common invariant subspace, some $W$
satisfies $fWx\ne0$ by the row span. The subspace contains
$RWx=(fWx)u$, hence $u$ and its entire orbit.
By the column span the subspace is the whole space.
Scalar shifts do not change invariant subspaces. The Lie algebra
of the traceless parts is thus irreducible and contains $R^0$.

In a basis with $R=e_1e_1\tr$, taking one and two commutators
with $R^0$ isolates, by linear combinations, the upper right and
lower left blocks of any element separately. Its block diagonal
part is also in the algebra. Let $V$ be the span of the lower left
columns. For each block diagonal $\diag(a,B)$ in the algebra
we get $(B-aI)V\subseteq V$ by taking commutators. Thus
$\R e_1\oplus V$ is invariant and $V=\R^{d-1}$. The transpose
argument gives all upper right rows, since a proper nonzero dual
invariant subspace would have a proper nonzero invariant annihilator.
Brackets of the two spaces of off-diagonal blocks span the
traceless block diagonals. This proves the proposition and
completes the proof of Theorem~\ref{th:C}.
\end{proof}

\subsection{What an invariant cone can certify}

The common proper cone in Theorem~\ref{th:C} suggests a converse
question. When is the scalar obstruction in Lemma~\ref{lem:return}
necessary? For flows preserving a proper cone, we can characterize
$\lambda\ge0$ by testing a single unit vector against every finite
listed word. The lengths of these words are unbounded.

\begin{prop}\label{prop:near}
Suppose the listed flows preserve a proper cone $K$. In free time,
$\lambda\ge0$ if and only if some real unit vector $p$ satisfies
\begin{equation}\label{eq:threshold}
                      p\tr Wp\ge1
          \qquad\text{for every finite listed word }W .
\end{equation}
Equivalently there is a unit vector $p$ for which adjoining the
single symmetric generator $pp\tr-I$ gives exponent zero.
\end{prop}

\begin{proof}
Choose $u$ interior to $K$ and a row $f$ interior to its dual.
There is $c>0$ with $f y\ge c\norm y$ for $y\in K$ by compactness
on the unit sphere. There is also $\epsilon>0$ with
$u\pm\epsilon x\in K$ for every unit $x$. Applying the first
inequality to $W(u\pm\epsilon x)$ and adding gives
$fWu\ge c\epsilon\norm W$. If $\lambda\ge0$, then $\norm W\ge1$
by \eqref{eq:rate}. Hence the closed convex hull of the orbit of
$u$ stays a positive distance from zero. It is invariant under
every $W$. At a nearest point $x$ to zero, the derivative of
the squared norm along the segment to $Wx$ gives
$x\tr Wx\ge x\tr x$. Thus $p=x/\norm x$ satisfies
\eqref{eq:threshold}.

Given \eqref{eq:threshold}, Lemma~\ref{lem:return} excludes
stabilization after adjoining $pp\tr-I$. This generator alone
has exponent zero. Conversely the enlarged infimum cannot exceed
the original one, proving the equivalences.
\end{proof}

Given a rational list of order five whose flows preserve a common
proper cone, it is undecidable whether there exists a single
real unit vector $p\in\R^5$ such that $p\tr Wp\ge1$ for every
finite listed word $W$ with arbitrary positive real durations.
Indeed, by Proposition~\ref{prop:near} this is the complement of
free stabilization. Theorem~\ref{th:C} gives undecidability even
when the cone is supplied, since the reduction provides
$K=\sum_i U_i\LL$ explicitly.

For general rational lists we leave the free switching problem
open in dimensions three and four. Our construction uses three
coordinates for the symmetric matrix and two for the normal
displacement in \eqref{eq:offset}. This count gives no lower
bound on the dimension required by other simulations.

\appendix
\section{A finite graph acting on periodic digits}\label{sec:program}

This appendix proves Lemma~\ref{lem:program}. We first obtain a
fixed program on one positive integer using modular tests, increment
and two exact divisions followed by multiplication. We then implement
it by \eqref{eq:edge}. The main issue is how to check the proposed
division by three or four while scanning a string whose length
cannot be stored in the finite control.

\subsection{Two transfers and a fixed machine}

We use a fixed two-counter machine with unit increments, conditional
decrements and separate zero branches. Its initial counters are
$(\rho,0)$, with $\rho$ a computable encoding of the input to a
universal computation. To recall why this model suffices, a tape
can be represented by two stacks of digits in a fixed base, using
nonzero symbols and zero for the empty stack. With a scratch register,
unit operations implement multiplication by the base and division
with remainder, keeping the bounded remainder in the control. These
give stack push and pop. A fixed number of registers can in turn be
stored as exponents of distinct fixed primes in one counter. Using
the other counter for scratch, an increment multiplies by the
corresponding prime. A conditional decrement divides in batches
and restores the original value if the remainder is nonzero.
The initial register encoding is computable. We take a fixed
program with a designated accepting halt and a computably
enumerable complete acceptance set. An input is accepted exactly
when its run reaches that label.

The following transfers implement such a machine in a form that
will allow division of a period length. The arithmetic is adapted
from the two-transfer construction in \cite[Two transfers, one load]{Four}.
In forward order write $n=2^x3^w$ and use moves
\[
      U:(x,w)\mapsto(x-1,w+1),\qquad
      V:(x,w)\mapsto(x+2,w-1).
\]
They multiply $n$ by $3/2$ and $4/3$ respectively, subject to
exact division. The chronological words
\[
                    L=UVUVUUU,\qquad R=VUVUVUV
\]
change $(x,w)$ by $(-1,3)$ and $(5,-1)$. Their componentwise
minimum prefix sums, including the empty prefix, are $(-1,0)$
and $(0,-1)$. Thus $L$ requires just $x\ge1$ and $R$ just
$w\ge1$.

At the boundary after $j$ machine instructions encode the two
counters $c_0,c_1$ by
\begin{equation}\label{eq:boundary}
             x=14\cdot 2^{c_0}3^{c_1}55^j,\qquad w=0 .
\end{equation}
For positive integers $d,r$ consider the group
\begin{equation}\label{eq:group}
                        L(RL^5)^r L^{14d-1}.
\end{equation}
The first $L$ supplies enough $w$ for $R$, and $RL^5$ restores
$x$ while increasing $w$ by $14$. Thus \eqref{eq:group} is
executable precisely for $x\ge14d$, consumes $14d$ units of $x$
and adds $14(3d+r)$ to $w$. Repeat whole groups until $x=0$,
then use $R$ until $w=0$. The two turns require nondivisibility
of $n$ by two and three respectively. The finite control permits
the first turn only between complete groups. Completion therefore
requires $14d\mid x_{\rm old}$ and gives
$x_{\rm new}=5(3d+r)x_{\rm old}/d$.

Since $55$ in \eqref{eq:boundary} is coprime to both counter
primes, the five choices below give the indicated changes of
$(c_0,c_1)$.
\[
\begin{array}{c|ccccc}
 (d,r)&(1,19)&(1,30)&(2,5)&(3,2)&(1,8)\\ \hline
 5(3d+r)/d&110&165&55/2&55/3&55\\
 \text{change}&(1,0)&(0,1)&(-1,0)&(0,-1)&\text{zero test}
\end{array}
\]
For $d=2$ or $3$, the condition $14d\mid x_{\rm old}$ allows the
decrement exactly when the corresponding counter is positive.
The last column leaves both counters unchanged. For its zero
test we count the $x_{\rm old}/14$ groups modulo two for $c_0$
or modulo three for $c_1$ and require a nonzero residue. Thus
the alternatives at a conditional instruction reproduce exactly
the machine branches.

We now reverse the finite graph. In this direction the only
multiplicative moves needed are
\begin{equation}\label{eq:ratiointeger}
      n\mapsto (k-1)n/k,\qquad k=3,4,\qquad k\mid n,\quad n>12 .
\end{equation}
Indeed a multiplication by $s/r$ in lowest terms is undone by
$r/s$ with $s\mid n$. A test on the former value $rn/s$ modulo
$d$ can be made on $n$ modulo $sd$, or retained as a separate
test. Start at $1$ and use increments to guess any integer greater
than $12$ at the accepting label. Run the reversed graph from
that label to the original initial label. The desired terminal
integer for input code $\rho$ is
\begin{equation}\label{eq:target}
                           n_*=2^{14\cdot 2^\rho}.
\end{equation}
Every accepting computation from this integer gives a reversed
path to $n_*$. The restriction in \eqref{eq:ratiointeger} loses
no such path since the forward moves only increase $n$.
Conversely, reversing a successful path to \eqref{eq:target}
gives a valid forward computation to the accepting label, without
any assumption on the guessed integer. Hence the reversed graph
can reach this target exactly for the accepted inputs. Since $w$
starts and ends at zero on an accepting computation, the counts
of $U$ and $V$ agree. In particular every such successful reversed
path has an even number of moves \eqref{eq:ratiointeger}.

\subsection{Full scans and a guessed split}

We next realize every operation of this fixed reversed graph on
$z(n)$ from \eqref{eq:code}. Work formally with $\tau=Pz$.
Deleting digit $e$ sends $\tau$ to $\tau/P-e$.
A \emph{scan to $e$}, for $e\ne0$, reads a string of zeros and
then $e$. If the total length is $s$, it sends
\begin{equation}\label{eq:scan}
                        \tau\longmapsto \tau/P^s-e .
\end{equation}
Thus $\tau=P^n/(1-P^n)$ is restored by a scan to one of length
$n$. Counting the length modulo a fixed integer, or up to a fixed
cutoff, performs every required test. Before a scan to one, the
change $\tau\mapsto\tau/(1+(1-P)\tau)$ gives
$P^n/(1-P^{n+1})$. The scan now has length $n$ and outputs
$P^{n+1}/(1-P^{n+1})$, so it increments $n$.

Every change $\tau\mapsto\tau/(1+j\tau)$ used below, with
$j\in\mathbb Z[P]$, acts on $z$ by $T_{jP}$. We attach it to
the start or end of an adjacent deletion, as in \eqref{eq:edge}.
Write $T$ in this appendix for $\tau\mapsto\tau/(1-\tau)$.
All arithmetic below is in formal series with $\tau$ divisible by $P$, so these changes are defined and preserve the first
nonzero coefficient and its position.

To execute \eqref{eq:ratiointeger}, guess a positive string of $b$
zero deletions and apply $T$ at the end. A legal guess has $b<n$.
With $l=n-b$ the result is
\begin{equation}\label{eq:split}
 \tau_0=\frac{P^l}{1-P^l-P^{l+b}}
       =P^l\sum_{i\ge0}(P^l+P^{l+b})^i .
\end{equation}
We want $l=n/k$, or $b=(k-1)l$. We require $k$ scans to one,
applying $T^{-1}$ at the end of the last scan, then a scan to
two with negation of its output. The next scan must be to one.

\textbf{Location of the first coefficient two.}
In \eqref{eq:split} the pure powers occur at $jl$, $j\ge1$.
The first contributions involving $P^{l+b}$ are one at $2l+b$
and two at $3l+b$ before combining equal exponents. If $b=al$
with integer $a\ge1$, the first coefficient two occurs at
$(a+2)l$, after $a+1$ ones. If $al<b<(a+1)l$ with $a\ge0$, the
first two occurs at $3l+b$, after $a+3$ pure powers and the one
at $2l+b$. The application of $T^{-1}$ after $k$ ones does not
change the next leading coefficient. The only alternative to the
intended split that can pass this test is therefore
$k=4$, $0<b<l$.

\textbf{The exceptional split.}
The first four ones in this case occur at $l,2l,2l+b,3l$.
Write $J$ for the remainder after the four scans, before $T^{-1}$.
It begins with $2P^b$. The next contribution is at $\min(2b,l)$,
from the exponents $3l+2b$ and $4l$ of \eqref{eq:split}. Its
coefficient is one unless $2b=l$, when it is two. The negated
output of the scan to two is
\[
                       2-P^{-b}J/(1+J).
\]
In $J/(1+J)=J-J^2+\cdots$, the square contributes $-4$ at $2b$.
Consequently the next leading coefficient is respectively
$3,2,-1$ according as $2b<l$, $2b=l$, or $2b>l$. Each fails the
required scan to one. For example $l=12$ and $b=4$ give $n=16$, with ones
at $12,24,28,36$ and a two at $40$, just as the first test
requires. The next coefficient after the prescribed changes is
three.

\textbf{The intended split.}
Put $t=P^l$, $m=k-1$ and $S=1+t+\cdots+t^m$. The $k$ scans to
one give
\[
       t^{-k}\left(\frac{t}{1-t-t^k}-\sum_{j=1}^k t^j\right)
                       =\frac{t(S+1)}{1-t-t^k}.
\]
Applying $T^{-1}$ gives $t(S+1)/S$. The negated scan to two
then gives $(S-1)/S$, and the next scan to one gives $-t^m/S$.
Its numerator now has precisely the desired exponent $ml$.

\subsection{Recovery of the periodic denominator}

The extra terms in $S$ must be removed without storing $l$.
We allow $m-1$ successive nonempty strings of zero deletions,
applying $T^{-1}$ at the end of each string. After $j$ strings
the state has the form
\[
        -\frac{P^{r_j}}{S-\sum_{i=1}^j P^{r_i}},
        \qquad ml=r_0>r_1>\cdots>r_j\ge1 .
\]
Each zero deletion lowers the exponent and $T^{-1}$ adds the
negative numerator to the denominator. A scan to $-1$ now gives
$H/(1+H)$, where
\[
            H=\sum_{i=1}^m P^{il}-\sum_{i=1}^{m-1}P^{r_i}.
\]
Applying $T^2$ on that last deletion gives $H/(1-H)$. We require
$m$ more scans to one.

For the correct guesses $r_i=(m-i)l$, $H=P^{ml}$ and each of
these scans restores the code for $ml$. Otherwise some uncancelled
negative term has least exponent $a$ not divisible by $l$, with
$a<ml$. In $H+H^2+\cdots$ all exponents below $a$ are multiples
of $l$, at most $m-1$ of them positive and below $a$. The nonzero
coefficients there are at most two because $m\le3$. At $a$ the
coefficient is $-1$, since sums of the earlier exponents are
multiples of $l$. The required scans cannot finish. Thus only
the correct guesses complete the recovery.

\subsection{Finite control and uniform bounds}

A scan is a loop reading zeros with an exit reading its specified
marker. A choice of the last zero in a string is implemented by
an alternative edge on zero. The numbers of scans in each routine
are fixed. Concatenation identifies terminal and initial vertices
of successive routines, or copies their first edges at a branch.
A test with no change of integer uses a full scan. Thus no
transition without a digit is needed. A last full scan tests
$n\ge2$ before arrival at a terminal vertex without exits.

The negation after the scan to two is carried by a sign in the
finite control. At a vertex storing $\sigma z$, $\sigma=\pm1$,
we replace $a,e,b$ in \eqref{eq:edge} by $\sigma a,\sigma e,\sigma b$,
using $T_{\sigma a}(\sigma z)=\sigma T_a(z)$. Each completed
move \eqref{eq:ratiointeger} changes the sign once, at the
destination of the scan to two. Increments and tests preserve
the sign. We start with positive sign. On a successful reversed
path to \eqref{eq:target} the counts of inverse $U$ and $V$
moves agree,
so the number of moves \eqref{eq:ratiointeger} is even. We may
therefore accept only at the positive terminal copy and leave
the negative copy as a dead end.

The scan calculations bound the next digit through the first
failure, including the three exceptional coefficients, by three
in absolute value. For the claimed uniform rational representation,
start with \eqref{eq:code}, whose numerator and denominator have
coefficient sums in absolute value at most two. A zero deletion
only divides a divisible numerator by $P$. A nonzero deletion
replaces $N$ by $(N-eQ)/P$. A transformation $T_{jP}$ adds
$jPN$ to $Q$, without changing $Q(0)=1$. In the norm given by
the sum of absolute coefficients these operations have bounds
from the triangle inequality and submultiplicativity. Between
restored codes the number of nonzero deletions and changes is
bounded by the fixed routines just described, even on a branch
about to fail. The unbounded strings of zero deletions do not
increase the norms. At each completed instruction we can use
\eqref{eq:code} again. This gives an effective uniform bound
independent of the integer and all guesses.

Finally formal legality of a specified finite path and equality
of the resulting rational functions can be checked exactly.
Enumeration gives the upper bound, and \eqref{eq:target} the
reduction. This completes the proof of Lemma~\ref{lem:program}.

\section{A rational circuit with twelve vertices}\label{sec:example}

We illustrate Construction~\ref{con:projection} on a polygon small
enough to check the order of the factors, the normal displacements
and the changes of frame explicitly. Each half of the circuit
implements one optional diagonal letter. The example does not
simulate a machine.

Take $D=1/2$. Choose the first six polygon vertices in order as
\[
            (5,0),\ (4,3),\ (3,4),\ (0,5),\ (-3,4),\ (-4,3)
\]
and take their negatives in the same order for the rest. The inward
normal at destination $i$ is $b_i=((w_i)_2,-(w_i)_1)\tr$.
Take $h_i=d$, $\varepsilon=2^{-24}$, and start at $0$. On the
first edge use $d=e_1$ and $e^\theta=2$ or $4$. On the second
use $d=-e_1$ and $e^\theta=2$. Both have $a=\mu=1$ and identity
frames. The next four are \eqref{eq:amplify} with $G=2$ and
$e^\theta=8$. The second half has the same six sets of operations.
Thus only vertices $3$ and $9$ have frame $\diag(2,1/2)$.
At each of $1$ and $7$ we may choose $e^\theta$ independently
from $\{2,4\}$, giving fourteen projections in all.

For an explicit check of the scale in \eqref{eq:read}, the first
edge has $w_1=(1,-3)\tr$, $b_1=(-3,-1)\tr$, $\gamma=1$.
Taking $e^\theta=2$ gives $c=5/4$, $s=3/4$ and
\[
        C_1 w_1=(1/4,3/4,0)\tr,\qquad
        \varepsilon C_1 b_1=(3/4,1/4,0)\tr .
\]
The normal supplies a positive least eigenvalue even though the
spatial entry of $C_1 w_1$ exceeds its first entry.

For each of the fourteen choices of $V_i$, ten vertices are
possible sources of a jump. For the resulting $140$ matrices
$A=V_iU_k$ define
\[
            b(A)=2A_{11}-\sum_{p,q=1}^3|A_{pq}|.
\]
On $t=1$ in $\LL$ both spatial coordinates have modulus at most
one, so $m(AX)\ge b(A)$ by the triangle inequality. Direct
rational substitution gives
\[
                  \min_{i,k,\ {\rm choices}} b(V_i U_k)
                   =\frac{70367750127601}{83886080}
             \qquad(k\ne i,i-1).
\]
For reproduction, compute $D_i$ in the order $1,\ldots,11,0$ by
\eqref{eq:offset}. For each operation divide the second vector in
\eqref{eq:read} by $\varepsilon$ to recover $C_i b_i$. Then
\[
        C_i=[\,C_i w_i\ \ C_i b_i\,][\,w_i\ \ b_i\,]^{-1}.
\]
Use \eqref{eq:maps} for the ten jump sources and take the minimum.
Sources $i$ and $i-1$ give $I$ and $aH(d,\theta)$ respectively.

Let $Z=P_0P_{11}\cdots P_1$ be the five-dimensional projection
product for one circuit. In lexicographic order of the choices
at $1$ and $7$, the four matrices $V_0 Z U_0$ have first rows
\[
        (16,0,0),\quad(20,12,0),\quad(20,12,0),\quad(34,30,0).
\]
Indeed a choice of $j$ diagonal letters acts by
$16\HH(\diag(2^j,1))$. These finite checks illustrate the general
identities. The uniform bounds for an arbitrary number of circuits
are proved in Lemmas~\ref{lem:jump} and \ref{lem:paths}.

\section*{Use of artificial intelligence}
OpenAI language models were used through Codex to develop and
check mathematical arguments, draft and revise the exposition,
and prepare the computational checks. The model designation
provided for this work is GPT-6.3 Astra. No formal verification
of this article is claimed.

\end{document}